\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs}
\usepackage[margin=1.05in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={De Rham loop cohomology},pdfsubject={Formal-loop cohomology, specialization and logarithmic residues}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathbb A}
\newcommand{\Pj}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\LH}{\mathrm{LH}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\HH}{\mathbb H}

\newcommand{\RG}{R\Gamma}

\newcommand{\Res}{\operatorname{Res}}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\hocolim}{\operatorname*{hocolim}}

\newcommand{\ii}{\mathrm i}
\newcommand{\cO}{\mathcal O}
\newcommand{\uv}{\mathbf u}
\newcommand{\vv}{\mathbf v}
\allowdisplaybreaks[2]
\title{De Rham loop cohomology}
\date{December 17, 2026}
\begin{document}
\begin{abstract}
A Betti version of the formal-loop cohomology algebra $LH$ of a smooth affine complex variety $X$ was introduced in \emph{Loops and mirrors} \cite{LM}. We construct here its algebraic de Rham realization and we endow it with a natural rational mixed Hodge structure. The fusion product and algebraic properties of $LH$ become in many cases easier to compute and respectively derive, via their de Rham version.  We show for example that the loop cohomology algebra is finitely generated. 
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

The aim of this paper is to realize the formal-loop cohomology of
\emph{Loops and mirrors} by algebraic de Rham complexes. This gives a
residue formula for fusion products and mixed Hodge structures that see the
contact filtration, its operations, and their variation in families.

\subsection{The Betti loop algebra of \emph{Loops and mirrors}}\label{sec:betti-recall}
Let $X$ be a smooth affine variety over $\C$. Choose a smooth
projective compactification $M$ whose reduced boundary
$D=\bigcup_{j\in I}D_j$ has simple normal crossings and supports an
ample divisor $A=\sum_j k_jD_j$ with $k_j>0$. A formal loop with
coefficients in a field $K/\C$ is a point of $X(K(\!(t)\!))$.
It extends uniquely to an arc in $M$. If its orders along the
$D_j$ are $v_j$, then it belongs to the pole stage
$F_P\mathscr L X$ precisely when $\sum_j k_jv_j\le P$. At
$P=0$ these are arcs in $X$.

In \cite[Definitions~3.18, 4.1 and~4.3]{LM}, normalized
Borel--Moore complexes $B_P$ for these stages form a direct system
under the closed pole inclusions. Betti loop cohomology is the
cohomology of their homotopy colimit. The images of the stage
cohomology groups give the contact filtration. There is a parity
grading, and a nowhere-vanishing algebraic volume form $\Omega$ on
$X$ gives an integer grading, denoted by a subscript $\Omega$.

The operation we want to compute is the \emph{fusion} product. Two inputs,
at two distinct marked points of the source and with pole bounds
$P$ and $Q$, specialize as the marks collide. The resulting class
has pole bound at most $P+Q$. This gives the filtered product
$B_P\otimes B_Q\to B_{P+Q}$ of
\cite[Definition~10.4 and Corollary~10.8]{LM}. The arc class gives
the unit, and rotation of the source gives the BV operator
\cite[Definition~12.5 and Theorem~12.12]{LM}. The collision
family and its closed fibre may be singular. To compute the
product we therefore use de Rham complexes with supports, not
restriction of ordinary differential forms to a smooth fibre.

\subsection{The de Rham comparison and fusion}
Write $B_P^{\dR}$ for the normalized de Rham complex of a pole
stage and put $B^{\dR}=\hocolim_P B_P^{\dR}$ and
$\LH^*_{\dR}(X)=H^*(B^{\dR})$. The de Rham groups have complex
coefficients and the contact filtration defined by the pole
stages.

\begin{theorem}[De Rham--Betti comparison]\label{thm:comparison}
There are canonical comparison equivalences of filtered complexes
\[
 (B^{\dR}_P)_P\ \simeq\ (B_P\otimes_{\Q}\C)_P .
\]
On cohomology they induce an isomorphism of filtered unital BV algebras
\[
 \LH^*_{\dR}(X)\ \xrightarrow{\ \sim\ }\ \LH^*(X;\Q)\otimes_{\Q}\C .
\]
This includes the integer-graded assertion for $\Omega$. The comparison on the arc stage is the usual period comparison on $X$. It identifies the contact spectral sequences, their products and their rotation operators, and is compatible with change of polarized compactification after passage to unfiltered loop cohomology.
\end{theorem}

On the full collision diagram, fusion is dual to a
compact-support boundary, evaluated against the base functional
that selects the boundary at the collision point. On a single
affine collision factor over $s$, the horizontal constant term
of a supported de Rham representative computes the specialized
class (Theorem~\ref{thm:ct}). The global boundary provides the
comparisons on overlaps; the constant term is a local formula,
not a chart-independent rule on cocycles.

\subsection{Mixed Hodge structures on one variety and in families}
For the volume grading write
$\operatorname{div}_M(\Omega)=-\sum_j a_jD_j$. For a contact vector
$\vv$, let $J(\vv)=\{j:v_j>0\}$, $w(\vv)=\sum_j k_jv_j$ and
$\mu(\vv)=2\sum_j(1-a_j)v_j$. The bundle $N_J^\times$ over the
open boundary stratum $D_J^\circ$ is the product of the
punctured normal lines for $j\in J$; for $J=\varnothing$ it is
$X$. We use the convention that $\Q(1)$ has weight $-2$.

\begin{theorem}[Mixed Hodge structures on the loop algebra and the contact spectral sequence]\label{thm:weights}
In the volume grading the pole-stage cohomology groups carry natural rational mixed Hodge structures, and the pole inclusions are morphisms. Their filtered colimit $L^*=\LH^*_{\Omega}(X;\Q)$ is a unital graded-commutative algebra in ind-mixed Hodge structures. More precisely, the contact filtration consists of mixed Hodge substructures, and fusion and the unit are morphisms
\[
 F_P L^i\otimes F_Q L^j\longrightarrow F_{P+Q}L^{i+j},
 \qquad \Q(0)\longrightarrow F_0 L^0 .
\]
Rotation is a morphism $L^i\to L^{i-1}(-1)$.

The contact spectral sequence is multiplicative in rational mixed Hodge structures. Its first page in total degree $k$ and contact weight $P$ is
\begin{equation}\label{eq:contact-mhs}
 E_1^{-P,k+P}\cong
 \bigoplus_{w(\vv)=P}
 H^{k-\mu(\vv)}(N_{J(\vv)}^\times;\Q)\bigl(-\mu(\vv)/2\bigr),
\end{equation}
where each ordinary cohomology group has Deligne's mixed Hodge structure. A differential vanishes whenever the corresponding source and target bidegrees on $E_1$ have disjoint sets of Hodge-theoretic weights. In particular, if $\operatorname{div}_M(\Omega)=-D$ and $H^r(N_J^\times;\Q)$ is pure of weight $2r$ for every $J,r$, then the sequence degenerates at $E_1$.
\end{theorem}

The construction also works in families. Let $\pi:\mathcal M\to T$ be a smooth projective morphism of relative dimension $n>0$ over a smooth complex algebraic variety. Let $\mathcal D=\bigcup_{j\in I}\mathcal D_j$ be a relative SNC divisor with labeled components and $\mathcal A=\sum_j k_j\mathcal D_j$ relatively ample, with fixed positive integer coefficients. Put $\mathcal X=\mathcal M\setminus\mathcal D$ and choose a nowhere-vanishing relative algebraic volume form $\Omega\in H^0(\mathcal X,\Omega^n_{\mathcal X/T})$. Write $X_t=\mathcal X_t$ and $\Omega_t=\Omega|_{X_t}$. We write $F^{\rm cont}$ for the contact filtration in families.

\begin{theorem}[Variation of the mixed Hodge structure on loop cohomology]\label{thm:variation}
For each pole bound $P$ and degree $k$, the rational pole-stage cohomology groups $H^k(B_{\Omega_t,P})$ form an admissible variation $\mathbb V_P^k$ of graded-polarizable mixed Hodge structures on $T$. Its underlying rational local system is the pole-stage system of \cite[Theorem~14.3]{LM}, and its fiber at $t$ carries the mixed Hodge structure of Theorem~\ref{thm:weights}. The pole maps are morphisms of variations. Consequently
\[
 \mathbb L^k=\varinjlim_P\mathbb V_P^k,\qquad
 (\mathbb L^k)_t=\LH^k_{\Omega_t}(X_t;\Q)
\]
is an ind-variation. Each contact piece $F_P^{\rm cont}\mathbb L^k=\operatorname{im}(\mathbb V_P^k\to\mathbb L^k)$ is a finite-rank admissible variation. Fusion, the unit, and rotation give morphisms of variations
\[
 \begin{gathered}
 F_P^{\rm cont}\mathbb L^i\otimes F_Q^{\rm cont}\mathbb L^j
     \longrightarrow F_{P+Q}^{\rm cont}\mathbb L^{i+j},\qquad
 \Q_T(0)\longrightarrow F_0^{\rm cont}\mathbb L^0,\\
 \Delta:F_P^{\rm cont}\mathbb L^k\longrightarrow
             (F_P^{\rm cont}\mathbb L^{k-1})(-1).
 \end{gathered}
\]
The contact spectral sequences of the fibers assemble, from $E_1$ onward, into a multiplicative spectral sequence of admissible variations.
\end{theorem}

\subsection{Finiteness and what the weights determine}
Purity is not needed for the next result. The proof uses the
weight bounds for the constant classes on the boundary rays and
works also in parity grading, without a volume form.

\begin{theorem}[Finite generation of loop cohomology]\label{thm:finite-generation}
Let $X$ be smooth complex affine and choose a polarized SNC
compactification as above. Write $L=\LH^*(X;\Q)$ in the parity grading
or $L=\LH^*_{\Omega}(X;\Q)$ in the integer grading when a volume form is
given. Let $F$ be the filtration of $L$ by images of the pole stages,
with $F_{-1}L=0$. Then:
\begin{enumerate}
\item The multiplicative contact spectral sequence stabilizes at
one finite page, simultaneously in every contact weight and degree.
\item The algebras $L$, $\gr_F L$, and
$\operatorname{Rees}_F L=\bigoplus_{P\geq 0} F_P L\,s^P$ are finitely
generated over $\Q$. Each is finite over an even subalgebra
generated by at most one homogeneous element per boundary component,
together with $s$ for the Rees algebra.
\item The degree-zero algebra $L^0$ is finitely generated, and
$L^k$ is finite over $L^0$ for every $k$. In parity these assertions
use $L^{\bar 0}$ and the two parity pieces.
\end{enumerate}
The same finiteness conclusions hold for the de Rham algebras over
$\C$.
\end{theorem}

The stabilization bound is for the chosen filtration. No
connectedness of boundary intersections is required. In the
log Calabi--Yau setting, compare the finite-module argument of
\cite[Lemma~17.2 and its proof]{LM}.

Consider now a positive log Calabi--Yau pair with maximal boundary.
Thus $M$ is connected of dimension $n>0$, $A$ is as above,
$\operatorname{div}_M\Omega=-D$, and some $n$ components of $D$ meet.
Write $L^j=\LH^j_\Omega(X;\Q)$, $R=L^0$, and $T^j$ for the
$R$-torsion in $L^j$, using non-zero-divisors of $R$.

\begin{theorem}[Torsion and top Hodge degree]\label{thm:torsion-weights}
For every $j\geq0$ one has
\[
 T^j=W_{2j-1}L^j=W_{2j-2}L^j,\qquad
 L^j/T^j=\gr^W_{2j}L^j.
\]
Every finite contact piece of the quotient has type $(j,j)$.
Over $\C$ there is a canonical splitting, compatible with every
contact cut,
\[
 L^j_\C=F_{\rm Hdg}^j L^j_\C\oplus T^j_\C .
\]
The first summands form a BV subalgebra and the second a BV ideal.
In particular $T^1=0$. In degree $n$ the first summand is
$R_\C u_\Omega$, where $u_\Omega$ is the arc image of $[\Omega]$;
it has contact piece $(F_P R_\C)u_\Omega$ at each bound $P$.
\end{theorem}

The theorem gives a canonical splitting over $\C$; it does not
assert a rational splitting. For a family with
$\operatorname{div}(\Omega)=-\mathcal D$, one finite \'etale cover
marking the connected components of all closed boundary
intersections makes the top-weight local systems constant, even
without maximality. In the maximal case it therefore makes the
filtered quotient algebra modulo torsion constant
(Corollary~\ref{cor:marked-purity}). This is not constancy of the
full variation. The Legendre family in Section~\ref{sec:cubic}
already has a moving Hodge line in its first contact piece in
degree one.

\subsection{Logarithmic splitting and rotation}
The weight filtration also controls what is lost in passing from
loop cohomology to its contact symbols. We obtain two different
results, under different hypotheses.

\begin{itemize}
\item If $K_M+D\sim_{\Q}cA$ with $c>0$ and every normal torus
bundle has $H^j$ pure of weight $2j$, including $X$ at
contact zero, the contact sequence degenerates at $E_1$.
The logarithmic symbols have canonical lifts compatible with
fusion and rotation (Theorem~\ref{thm:positive-pss}).
\item For a smooth ample anticanonical divisor in dimension
$n\ge2$, the contact sequence also degenerates. Rotation on the
abutment can be nonzero only in degrees $n$ and $n+1$. From
degree $n+1$ its image is confined to the contact-zero image of
ambient cohomology (Theorem~\ref{thm:anticanonical-bv}).
\end{itemize}

\subsection{The comparison with symplectic cohomology}

The Loop--Floer Conjecture of \cite{LM} states that there is an isomorphism of filtered BV algebras $\LH^*_{\Omega}(X;\Q)\simeq SH^*_\Omega(X;\Q)$.
This was proved in
\cite[Theorems~1.1--1.2]{LF}, which thus endow by transport symplectic cohomology
$SH^*_\Omega(X;\Q)$ with an ind-mixed Hodge structure.
In the corresponding contact spectral sequence, differentials
between terms with disjoint Hodge-theoretic weights vanish.
Theorem~\ref{thm:anticanonical-bv} gives the same restrictions
on the Floer BV operator, and under the hypotheses of
Theorem~\ref{thm:positive-pss} we obtain an isomorphism of
filtered BV algebras
\(
 H^*_{\log}(M,D)\simeq SH^*_\Omega(X;\Q).
\)

\subsection{Examples}
The examples at the end of the paper test different parts of the theory. We compute the
full BV algebra of the complement of a smooth plane cubic and
exhibit variation in a family of such complements. The hyperbola
exchange illustrates how the residue formula retains terms of
lower contact. The quadratic graph complement illustrates what
happens without a volume form: the parity contact sequence has
nonzero differentials on two pages and the loop algebra vanishes.

\par\medskip\noindent\textbf{Organization.}
Sections~\ref{sec:stages}--\ref{sec:affine} construct the de Rham
realization and compute fusion. Section~\ref{sec:faces} describes
the contact symbols by logarithmic forms.
Sections~\ref{sec:hodge} and~\ref{sec:hodge-structure} establish
the Hodge structures, their variation, and the consequences for
finiteness and torsion. Section~\ref{sec:hodge-applications}
proves the splitting and rotation theorems and illustrates them.
Section~\ref{sec:examples} gives three further computations.

\begingroup
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use}  AI was an essential collaborator in the development of the project on {\it Loops and mirrors}, which was conceived, guided, and curated by N. Budur. This paper is part of this project, however its AI-generated content has not yet been verified.

\subsection*{Acknowledgements} The work was supported by KU Leuven
Methusalem METH/21/03 and FWO grants G0B3123N and G021127N.
The project used LLMs available with a ChatGPT Pro subscription.
\endgroup

\section{De Rham complexes of pole stages}\label{sec:stages}

\subsection{Finite-type complexes and orientations}
For a separated complex scheme $Y$ of finite type let $C_c(Y)$ be its
compactly supported algebraic de Rham complex. For $Y$ smooth with smooth
proper compactification $\overline Y$ and SNC boundary $B$, a model is
\[
 C_c(Y)=\RG\bigl(\overline Y,
             \Omega_{\overline Y}^{\bullet}(\log B)(-B)\bigr).
\]
For arbitrary $Y$ take the relative de Rham complex of a proper
compactification and its boundary, computed on a proper hyperresolution
of the pair \cite[\S\S8.2--8.3]{DeligneIII}. These complexes depend only
on $Y_{\rm red}$. The comparison by integration on the smooth proper
terms, using GAGA and the analytic Poincar\'e lemma, gives the
compact-support comparison by proper descent and localization.

Write $D_{\BM}(Y)=C_c(Y)^\vee$ for the derived linear dual over $\C$.
Its degree $-i$ cohomology is de Rham Borel--Moore homology in degree
$i$. For a closed embedding in a smooth $n$-dimensional variety $V$,
Hartshorne's support model and comparison
\cite[Ch.~II, \S3 and Ch.~IV, Theorem~1.1 and Corollary~1.2]{Hartshorne}
give
\begin{equation}\label{eq:ambient}
 H^{-i}D_{\BM}(Y)=H^{2n-i}_{Y,\dR}(V).
\end{equation}
In particular, for $Y$ smooth of dimension $d$ the group on the left
is ordinary $H^{2d-i}_{\dR}(Y)$, also when $Y$ is nonproper.

We use the complex orientation and ordinary integration of forms.
The class $(2\pi\ii)^{-1}dx/x$ evaluates to $1$ on the positive circle.
We take its local cohomology boundary to be the Thom class evaluating
to $1$ on the positively oriented transverse disk. Smooth traces and
Gysin maps use the product orientation in higher dimension. Equivalently,
we retain the Tate lines in algebraic purity and use their periods when
suppressing them over $\C$. We use this normalization for both the
angular class and the Thom isomorphism in the residue calculation.

We need the finite-type operations on whole diagrams of complexes.
Over a finite-type base $T$ we work in the stable $\infty$-category
$\operatorname{Ind}D^b(\operatorname{MHM}(T))$. Write $\Q_Y$ for the
constant object with unshifted rational realization. We use Saito's
operations \cite[Theorem~0.1]{Saito} with the enhancements of
\cite[5.20--5.23 and Theorem~6.1]{Tubach} and
\cite[\S2.1, Theorem~4.1.1 and Proposition~4.2.6]{TubachStacks}.
In particular, pullback, compact direct image and exterior product
commute with rational realization. The operations include localization,
the base-change and projection-formula equivalences, and the smooth
trace
\[
 f_!\Q_{Y'}(e)[2e]\longrightarrow\Q_Y
       \qquad (f:Y'\to Y\ \text{smooth of relative dimension }e),
\]
the counit under smooth purity. Their composition and base-change
compatibilities are used before passage to the homotopy category.
At a point we take the unfiltered de Rham realization, extended to
ind-objects by filtered colimits. Applied to the compact direct image
of $\Q_Y$ this gives $C_c(Y)$ by the proper-pair comparison above.
Under the period comparison the smooth trace is oriented integration.
The dual of compact-support restriction to a closed subscheme is
proper pushforward in the homological complexes.

\smallskip\noindent\emph{Components and dimension zero.}
We may work one connected component at a time. Indeed, the
idempotents of the components of $X$ split each reduced pole stage.
On a field-valued loop every idempotent is constant. In the binary
family write the image of an idempotent in the basis $1,z$ over
Laurent series in $q=z^2-s^2$. The coefficient of $1$ in its
$q^0$ term is regular on each bounded stage. For $s\ne0$ it is
the average of the two values at the marks, each in $\{0,1\}$.
For $s=0$ it is the value on the output loop. Thus its level
$1/2$ is open and closed and misses the central fiber. Inputs
on distinct components have zero product, and inputs on the same
component can specialize only to that component. When $X$ is
zero-dimensional, the stages for each point are points and the
collision for equal labels is the constant family. Thus
$L=\Q^{\pi_0(X)}$ in degree zero with componentwise product and
zero rotation, and the Rees algebra is $L[s]$. In applying the
positive-dimensional presentation results of \cite{LM} below we
may therefore assume $\dim X>0$.

\subsection{Normalization and descent}
The pole stage $F_P\mathscr L X$ admits a cover by finitely many nice
\'etale charts $U=Y\times\A^J$ with $Y$ affine of finite type and $J$ at most
countable. Its iterated overlaps are again affine and nice
\cite[Theorem~3.10, Remark~3.11 and Lemma~3.12]{LM}. We call the
projection $U\to Y$ a finite-factor projection. A regular function
is retained in $Y$ if it factors through this projection, and a
closed subscheme is retained if it is the scheme-theoretic inverse
image of a closed subscheme of $Y$. Any finite list of functions
and finitely presented closed subschemes can be retained by adjoining
finitely many of the affine coordinates to $Y$.

In volume grading each factor has a locally constant index $\delta_Y$.
For a smooth comparison $v:Y'\to Y$ of relative dimension $e$,
\cite[Proposition~3.14(i), (iii)]{LM} gives
\begin{equation}\label{eq:delta}
                \delta_{Y'}=v^*\delta_Y+e .
\end{equation}
For a presented family $S\to T$ use the relative indices of
\cite[Proposition~8.2(i)--(ii)]{LM}. They exclude the dimension of
$T$, satisfy \eqref{eq:delta}, add under products and restrict to the
indices on fibers. Retain the map to the base on each factor, working
locally on $T$ as needed. For $g:Y\to T$ the corresponding term is
\[
                 g_!\Q_Y(\delta_{Y/T})[2\delta_{Y/T}].
\]
Shifts and twists are taken on the respective open and closed loci.
By \eqref{eq:delta} the smooth trace maps the term of $Y'$ to that of
$Y$ over $T$.

At a point, writing $Y_{a,\beta}$ for the factors of the finitely
many overlaps in \v Cech degree $a$, set
\begin{equation}\label{eq:stage-dR}
 C_P=\left|[a]\longmapsto
          \bigoplus_\beta C_c(Y_{a,\beta})[2\delta_{Y_{a,\beta}}]\right|,
       \qquad B^{\dR}_P=C_P^\vee .
\end{equation}
The bars denote geometric realization. Faces and degeneracies use
trace on the descended smooth maps. The chart maps for degeneracies
come from the open and closed diagonals of the separated \'etale
atlas maps. On a single factor of index $\delta$ the degree-$q$
cohomology of the dual is $H_{2\delta-q}^{\BM,\dR}(Y)$.
The notation in \eqref{eq:stage-dR} allows different choices of
factor at different occurrences of an overlap.

In parity grading periodize each finite-factor complex by
$K\mapsto K\otimes_\C\Lambda_\C$, omitting the index. Over a base
apply this construction to the complex realization of the
finite-type terms. For relative dimension $e$ use the trace of
degree $-2e$ multiplied by $u^e$, a map of degree zero. Tensor
products and duals of periodic complexes are over $\Lambda_\C$,
and scalar maps such as the base functional in Section~\ref{sec:fusion}
are extended to this ring. These conventions apply to all the
constructions below.

\smallskip\noindent\emph{Refinements of one chart.}
Suppose two projections of a chart
$U=Y\times\A^J=Y'\times\A^{J'}$ satisfy $a=va'$ for $v:Y'\to Y$.
The map $v$ is smooth and surjective \cite[Lemma~3.13]{LM}.
Let $b,b'$ be the two zero sections. For $y\in Y(\C)$,
$b'$ sends $v^{-1}(y)$ into $a^{-1}(y)=\A^J$. Multiplying the
coordinates there by $\tau$ and applying $a'$ gives a homotopy
from the constant map with value $a'b(y)$ at $\tau=0$ to the
identity at $\tau=1$. It is algebraic on the finite-dimensional
fiber since each coordinate function of $Y'$ involves only
finitely many of the affine coordinates. In particular every
fiber is contractible. The open images of the relative-dimension
loci of $v$ are disjoint by connectedness of the fibers, hence
also closed. On the piece of dimension $e$, compact base change
identifies the rational stalk of the normalized trace with
\[
       \RG_c(v^{-1}(y),\Q)[2e]\longrightarrow\Q .
\]
This is an equivalence by oriented Poincar\'e duality. Rational
realization is conservative on bounded Hodge complexes by exactness
and faithfulness on the heart. Thus the trace is an equivalence
already there, and also after de Rham realization or periodization.

\smallskip\noindent\emph{The coherent diagram.}
Let $\mathcal I$ index the occurrences of charts and their maps in
the \v Cech diagram, or in a multiple \v Cech diagram comparing
atlases. Let $p:\widetilde{\mathcal I}\to\mathcal I$ forget a
choice of finite factor. More precisely, an object over $U$ is a
finitely generated subalgebra $A\subset\Gamma(U,\cO_U)$ such that
$U\to\operatorname{Spec}A$ is a finite-factor projection retaining
the prescribed data. There is a unique arrow from $(U,A)$ to
$(V,B)$ over $v:U\to V$ if $v^*B\subset A$, and none otherwise.
The induced finite-type maps are smooth
\cite[Lemmas~3.13 and~3.15]{LM}. Transitivity of smooth purity
and of the counits gives a coherent covariant functor $F$ of
normalized compact-support terms on $\widetilde{\mathcal I}$.

For $U\in\mathcal I$ the inclusion
$p^{-1}(U)\to(U\downarrow p)$ is initial. Indeed, for an object
$(v:U\to V,B)$ of the comma category, the arrows to it from the
fiber form the poset of allowed $A$ containing $v^*B$, ordered by
reverse inclusion. This poset is nonempty and cofiltered by
\cite[Lemma~3.15(i), (iii)]{LM}, applied to generators of $B$.
Its nerve is contractible. The right Kan extension therefore satisfies
\[
 (\operatorname{Ran}_p F)(U)
   \simeq\lim_{(U,A)\in p^{-1}(U)} F(U,A)
   \xrightarrow{\ \sim\ } F(U,A_0)
\]
for any allowed $A_0$. The last arrow is evaluation on a contractible
index category on which all arrows act by equivalences, by the
preceding calculation. Thus the counit
$p^*\operatorname{Ran}_p F\to F$ is an equivalence of diagrams.
This defines the diagram in \eqref{eq:stage-dR} with its composition
homotopies. The same evaluation shows that applying a realization
functor commutes with this particular Kan extension.

\smallskip\noindent\emph{Closed inclusions and products.}
For a finite chain of pole stages use an atlas of the largest
stage and retain all the closed substages at once. Do the same for
finite diagrams of pole bounds in collision families
\cite[Proposition~7.9]{LM}. The closed factors have the restricted
indices. Their squares with the comparison maps are Cartesian,
since they are so after pullback along the faithfully flat
finite-factor projections. Base change thus makes compact-support
restriction compatible with trace. For a commuting square consisting
entirely of smooth comparisons, transitivity of trace along the
two composites gives the compatibility even when the square is
not Cartesian.

Apply the Kan extension argument with values in diagrams of these
restrictions, or of their localization triangles. Forgetting some
of the prescribed data gives cofinal inclusions of presentation
posets ordered toward refinement, compatibly with restriction and
repetition of occurrences \cite[Lemma~3.15(i)--(iii)]{LM}. Hence
the constructions on finite strings agree under restriction and
give the full diagram of maps $C_{P+1}\to C_P$. Dualizing gives
the direct system of pole stages. For exterior products start with
product factors and use the cofinal refinements retaining both
sets of coordinate functions. The finite-type exterior product
then gives the comparison on the chart diagrams.

\smallskip\noindent\emph{Atlas descent and boundedness.}
Pull a second atlas back to a chart $U=Y\times\A^J$ of the first.
By finite presentation the resulting cover descends, after a finite
enlargement $Y'=Y\times\A^e$, to an \'etale cover $V\to Y'$.
Surjectivity descends along the faithfully flat projection $U\to Y'$,
and the entire nerve over $U$ is obtained by base change. Consider
the augmented trace nerve on $Y'$ before compact direct image.
After pullback to $V$ the diagonal section of $V\times_{Y'}V\to V$
gives an extra degeneracy by insertion in the first position.
Thus the augmentation becomes an equivalence. Surjective \'etale
pullback is conservative by \'etale descent and purity
\cite[Theorem~4.1.1(7)--(8) and Proposition~4.1.4]{TubachStacks}.
This proves the augmentation on $Y'$. Compact direct image and
the affine trace give the original term on $Y$. Applying this
argument in both directions of the bisimplicial common refinement
identifies the two realizations. Iterated common refinements give
the composition comparisons, also for the diagrams of closed
inclusions and products.

For a presented family $S\to T$ denote the relative realization by
$E_{S/T}$, using its complex realization when working with complex
coefficients. Geometric realization preserves cofiber sequences.
Thus a closed subfamily and its open complement give the
compact-support localization triangle. Compact base change
identifies the fiber of $E_{S/T}$ at $a$ with the normalized
compact-support complex of $S_a$. Exterior products commute with
realization in each variable, and the diagonal is cofinal for
bisimplicial realization. These assertions also hold in parity.

On a nice stratum, comparison with its one-chart atlas reduces the
realization to a single finite-factor term. The pole stages and
collision families have finite filtrations by such differences
\cite[Theorems~3.10 and~7.1 and Proposition~7.9]{LM}. Induction
in the localization triangles puts the relative realizations in
$D^b(\operatorname{MHM}(T))$ in volume grading. In parity the same
argument gives perfect periodic complexes at a point, since each
finite-type term is perfect and there are only finitely many
successive cofibers.

\subsection{Comparison of the filtered complexes}
Apply the compact-support period comparison to the finite factors
before geometric realization in \eqref{eq:stage-dR}. This identifies
the diagram with the rational Betti trace diagram extended to $\C$.
Extension of scalars commutes with realization. At each pole stage
the rational compact-support complex is perfect by the same finite
filtration, so its dual also commutes with extension of scalars.
In parity use the corresponding extension
$\Q[u,u^{-1}]\to\Lambda_\C$. The pole identifications of
\cite[Proposition~5.8 and Corollary~9.2]{LM} now give
\[
          B_P^{\dR}\simeq B_P\otimes_{\Q}\C
\]
as a diagram in $P$. The order of these operations avoids any
interchange of scalar extension with infinite products in a dual
totalization. At $P=0$ smooth duality on arc jets and pullback
along the affine jet projections give ordinary cohomology of $X$
with shift zero. The comparison there is integration on $X$.
Passing to the filtered colimit proves the additive assertion of
Theorem~\ref{thm:comparison}.

\section{Fusion as a compact-support boundary}\label{sec:fusion}

\subsection{Extracting the base coefficient}
Write $j:\Gm\hookrightarrow\A^1$ and $i:\{0\}\hookrightarrow\A^1$.
For a restriction $\rho$ we use relative cochains with differential
\[
             D(a,b)=(da,-\rho a-db).
\]
The pairing with a relative chain $z$ is
$\int_z a+\int_{\partial z}b$. We take the connecting homomorphism
given by lifting a cocycle and differentiating the lift. Indeed, if
$\rho\widetilde c=c$ and $dc=0$, then
$(d\widetilde c,0)-(0,c)=D(\widetilde c,0)$.
In particular the normal disk pairs to $1$ with the relative class
of $(0,(2\pi\ii)^{-1}ds/s)$.

Compactifying $\Gm$ by $\Pj^1$ with boundary ordered as $0,\infty$
gives
\[
 H^1_{c,\dR}(\Gm)=\C^2/\C(1,1),\qquad H^2_{c,\dR}(\Gm)\simeq\C .
\]
The boundary for $\{0\}\subset\A^1$ takes $1$ to $[(1,0)]$.
Set $\lambda([(a,b)])=a-b$. This determines a unique morphism
$\lambda:C_c(\Gm)[1]\to\C$ in the derived category of vector spaces.
In parity we periodicize the base complex $C_c(\Gm)$ as well as
the stage complexes. We extend $\lambda$ by scalars to $\Lambda_\C$
and take all tensor products and duals of periodic complexes over
this same ring.

Let $S\to\A^1$ be the binary collision at pole bounds $P,Q$ and put
$E=E_{S/\A^1}$. The coordinates $t_1=z-s$, $t_2=z+s$ at the separated
marks and $t=z$ at the central mark give
\begin{equation}\label{eq:ends}
 i^*E\simeq C_{P+Q},\qquad j^*E\simeq\underline V_{\Gm},
                \qquad V=C_P\otimes C_Q .
\end{equation}
These are equivalences of the descended complexes over the indicated
bases \cite[Lemmas~9.4(iii) and~9.5(i)--(ii)]{LM}. In particular
the second holds over the whole punctured line. The relative
index there is the sum of the two input indices. Applying compact
supports to $j_!j^*E\to E\to i_*i^*E$ and using \eqref{eq:ends}
gives the boundary
\[
 \partial_c:C_{P+Q}\longrightarrow C_c(\Gm)[1]\otimes V .
\]
Define de Rham fusion by
\begin{equation}\label{eq:fusion-def}
   m^{\dR}_{P,Q}=\big((\lambda\otimes1)\partial_c\big)^\vee:
     B_P^{\dR}\otimes B_Q^{\dR}\longrightarrow B_{P+Q}^{\dR}.
\end{equation}
Perfectness at the two input stages identifies the source of the
dual with the displayed tensor product.

On a finite factor $T\to\A^1$ put $T^\times=T|_{\Gm}$ and
$T_0=T|_{\{0\}}$. Choose a proper compactification $K$ of $T$ and
write $B=K\setminus T$, $C=K\setminus T^\times$. The relative
complexes for $(K,C)$, $(K,B)$ and $(C,B)$ compute compact supports
of $T^\times$, $T$ and $T_0$, respectively. The boundary of this
triple takes a cocycle $(c,b)$ on $(C,B)$ to $(0,c)$ on $(K,C)$.
Indeed, in compatible cochain models with surjective restrictions
one may add $D(\widetilde b,0)$ for a lift of $b$ to $C$, reducing
to a cocycle on $C$ vanishing on $B$. The preceding calculation then
applies, and the change in $(0,c)$ is exact. Proper hyperresolutions
give the relative de Rham models for singular compactifications.

\subsection{Comparison with the inward ray}\label{subsec:inward-ray}
In the analytic base put $H=[0,\infty)$ and $L=(0,\infty)$, with
$L$ oriented toward $0$. The closed inclusions $H\subset\C$ and
$L\subset\C^*$ give a restriction map of compact-support localization
triangles. For the constant sheaf on $H$, the scalar boundary
\[
          \partial_H:\C\xrightarrow{\sim}\RG_c(L;\C)[1]
\]
is an equivalence since $H_c^*(H)=0$. Restriction to $L$ followed
by $\partial_H^{-1}$ sends the boundary at $0$ to $1$ and vanishes
on $H_c^2(\C^*)$. Hence the composite is precisely $\lambda$ after
period comparison. Tensoring with $V$, with the base first, identifies
the transpose of \eqref{eq:fusion-def} with the compact-support
boundary for $E|_H$ followed by $\partial_H^{-1}\otimes1$.

Write $j_H:L\hookrightarrow H$. In the localization triangles
for the adjunction
\[
 E|_H\longrightarrow Rj_{H,*}j_H^*(E|_H)\simeq\underline V_H
\]
the map on $L$ is the identity and the boundary for the target
is $\partial_H\otimes1$. Naturality identifies the normalized
boundary for $E|_H$ with the map of stalks at zero, namely the
generization $i^*E\to V$. This is the dual restriction calculation
of \cite[Lemmas~5.2 and~10.2]{LM}. Its dual gives the inward-ray
fusion of \cite[Definition~10.4 and Proposition~10.5]{LM}, including
for nonproper collision families.

Let $\theta_s=(2\pi\ii)^{-1}ds/s$. To check the sign, choose a smooth
radial cutoff $\chi$ equal to $1$ near $0$ and to $0$ near infinity.
The form $d\chi$ represents $[(1,0)]$. In the complex orientation
$dr\wedge d\arg s$ one has
\[
          \int_L d\chi=1,\qquad
          \int_{\C^*}\theta_s\wedge d\chi=1.
\]
Thus $\theta_s\frown[\Gm]$ is the inward ray with boundary $[0]$.
On a finite factor with a specified product trivialization over
$\Gm$, let $\xi$ be the input Borel--Moore class after affine
pullback. Transporting the exterior product by this trivialization,
we obtain the specialization of \cite[Lemma~5.3]{LM} in the form
\begin{equation}\label{eq:gysin-fusion}
    \xi\longmapsto\partial_{\BM}
         \bigl(\theta_s\frown([\Gm]\boxtimes\xi)\bigr).
\end{equation}
The base class is the first factor in both the cap and the exterior
product.

\smallskip\noindent\emph{Restriction to collision charts.}
For a finite factor $\pi:T\to\A^1$ of a collision chart, let $\delta$
be its relative index, read on each open and closed index locus.
Write $E_T=R\pi_!\C_T[2\delta]$ in the volume grading, and
$E_T=R\pi_!\C_T\otimes_\C\Lambda_\C$ in parity. The augmentation of the
compact-support trace diagram, restricted to $\Gm$, gives
$q_T:j^*E_T\to\underline V_{\Gm}$. Let $\partial_T$ be the boundary
from $i^*E_T$ to $\RG_c(\Gm,j^*E_T)[1]$. By naturality of
localization the transpose of fusion restricted to this chart is
\[
       (\lambda\otimes1)\,\RG_c(q_T)[1]\,\partial_T .
\]
The projection formula makes $\RG_c(q_T)$ linear for the action
of cochains pulled back from $\Gm$. The transpose of the scalar
functional is the angular cap of the fundamental class computed
above. Consequently one first restricts the exterior input, including
$[\Gm]$, from the entire separated family to the chart, then applies
the arrow
\[
 D_{\BM}(T^\times)[-2\delta-2]
 \xrightarrow{\ \partial_{\BM}(\theta_s\frown-)\ }
 D_{\BM}(T_0)[-2\delta].
\]
Here the angular class is pulled back along $\pi$. The extra two
degrees on the left account for the parameter line. In parity use
the periodic complexes, omitting the index shifts and retaining the
canonical identification of the even base shift. The augmentation,
localization and projection formula are compatible with smooth
purity and closed restriction on the compact-support diagrams.
After duality these arrows therefore form a coherent morphism on
the full diagram of charts, overlaps and refinements.

\smallskip\noindent\emph{Choice of lift.}
Suppose the whole punctured factor is identified with $\Gm\times U$.
Fiber Gysin at $s=1$ maps $H_{i+2}^{\BM}(\Gm\times U)$ onto
$H_i^{\BM}(U)$.
By K\"unneth its kernel is
\[
 H_1^{\BM}(\Gm)\otimes H_{i+1}^{\BM}(U)
   =\theta_s\frown\bigl([\Gm]\boxtimes H_{i+1}^{\BM}(U)\bigr).
\]
Since $\theta_s^2=0$, the angular cap kills this kernel. Thus any
lift of $\xi$ at $1$ can replace $[\Gm]\boxtimes\xi$ in
\eqref{eq:gysin-fusion}. The product hypothesis matters here.
For instance, take the smooth family
$y((s-1)x-1)=1$. The extending form $d\log((s-1)x-1)$ vanishes on
the fiber at $1$ and restricts at $0$ to $d\log(-x-1)$, a nonzero
class on $\Gm$. For a class extending over this smooth family the
cap and boundary give restriction to the central fiber by the
projection formula.

\subsection{Rotation and the algebra comparison}
Let $r_\lambda\gamma(t)=\gamma(\lambda t)$. The automorphism
$(\lambda,\gamma)\mapsto(\lambda,r_\lambda\gamma)$ of the product
family over $\Gm$ acts on relative compact supports by
$(r_\lambda)_!=(r_{\lambda^{-1}})^*$. We take its Verdier dual
over $\Gm$, using the finite presentations and transition maps
of \cite[proof of Proposition~12.4]{LM}. On the product the dual
object is the tensor product of the base dualizing object and the
constant complex with fiber $B_P^{\dR}$. Cancel the invertible base
factor and apply the resulting endomorphism to constant sections.
This gives a coaction
\[
  B_P^{\dR}\longrightarrow
       \RG_{\dR}(\Gm)\otimes B_P^{\dR}.
\]
On a smooth equivariant global factor this is ordinary pullback by
the positive action. Restriction at $\lambda=1$ is the identity.
Projection onto $H^1_{\dR}(\Gm)[-1]$, with generator
$d\lambda/(2\pi\ii\lambda)$, defines the operation $\Delta_{\dR}$
of degree $-1$. The coaction on cohomology takes $a$ to
\[
          1\otimes a+\frac{d\lambda}{2\pi\ii\lambda}
                                       \otimes\Delta_{\dR}a .
\]
In parity we use the scalar extension of this projection.

Integration around the counterclockwise circle extracts this
coefficient with positive sign. Indeed, for singular chains in
degrees $-j$ with differential $+\partial$, the comparison from
ordinary scalar cochains to the dual complex multiplies degree $j$
by $(-1)^{j(j+1)/2}$. The minus sign in degree one cancels the
Koszul sign from evaluating the coefficient map on the parameter
chain, both of degree $-1$
\cite[Definition~12.5 and proof of Proposition~12.14(i)]{LM}.
In particular a normal coordinate of weight one contributes $+1$
on its unit-period angular class.

The period comparisons intertwine fusion and rotation on the
filtered diagrams, including the localization triangles of the
closed pole stages. They therefore identify the induced operations
on the contact spectral sequences. The unit comes from $1$ on the
arc jets. Associativity, graded commutativity, the BV identity on
cohomology and strong convergence now follow from
\cite[Theorems~1.1--1.2]{LM}. For two compactifications the closed
pole inclusions of \cite[Proposition~11.8 and Corollary~12.13(i)]{LM}
go in both directions after rescaling the bounds. Their composites
are pole transitions. Our comparisons respect the proper traces of
these inclusions and both operations, proving the compactification
assertion on passage to the cofinal colimits. This proves
Theorem~\ref{thm:comparison}. The local computation of the transpose
$(\lambda\otimes1)\partial_c$ is given in Theorem~\ref{thm:ct}.

\section{Affine collision factors}\label{sec:affine}

\begin{theorem}[Affine residue formula for fusion]\label{thm:ct}
On a single affine collision factor $T\subset\A_s^1\times\A^n$ the
dual operation has the following formula on cocycles. Let
$f_1,\ldots,f_b$ cut out the support of $T$. Take the exterior product
of the separated inputs with the complex fundamental class of $\Gm$
and restrict it to the punctured factor, using the normalized smooth
pullbacks. Represent this class by a supported de Rham cocycle $\eta$
in the augmented localization \v Cech complex for $(f_1,\ldots,f_b)$.
For $J\subset\{1,\ldots,b\}$, expand its component after inverting
$f_J(0,x)$, where $f_J=\prod_{j\in J}f_j$. Write
\[
 \eta_J=u_J(s)+ds\wedge v_J(s),\qquad
 u_J,v_J\text{ involving only the differentials }dx_i .
\]
Then the specialized class on $T_0$ is represented by
\begin{equation}\label{eq:ct}
               \bigl([s^0]u_J(s)\bigr)_J .
\end{equation}
A summand with $f_J(0,x)=0$ identically has zero target. If the whole punctured factor is a specified product, any supported lift of the input class at $s=1$ gives the same answer. A representative of pole order at most $h$ in the explicit denominator $s$ requires Taylor expansion only modulo $s^{h+1}$ after the remaining denominators are inverted on the output open sets.
\end{theorem}

A single factor computes a pole-stage product under the global
finite-model and endpoint hypotheses of \cite[Lemma~10.9(ii)--(iii)
and Proposition~10.10]{LM}. In general the compact-support boundary
provides the comparisons on overlaps, including the homotopies
needed to descend \eqref{eq:ct}. Horizontal constant terms need
not commute strictly with changes of chart. The order $h$ bounds
the expansion of a chosen representative on one factor.

We prove the affine formula in Theorem~\ref{thm:ct}. Work in a
finite collision factor $T\to\A^1_s$ with a closed embedding
$T\hookrightarrow M=\A^1_s\times\A^n$. Write $B=\C[x_1,\ldots,x_n]$,
$A=B[s]$, and take equations $f_1,\ldots,f_r\in A$ for the support
of $T$. Put $M_0=\A^n$, $M^\times=\Gm\times\A^n$,
$T^\times=T\cap M^\times$, and $T_0=T\cap M_0$.
For $J\subseteq\{1,\ldots,r\}$ set
$f_J=\prod_{j\in J}f_j$ and $g_J=f_J(0,x)$, with $f_\varnothing=1$.
A localization at zero denotes the zero ring.

\smallskip\noindent\emph{The cochain map.}
Use the augmented localization \v Cech complex of differential
forms. Its columns of degree $p$ on $M^\times$ and $M_0$ are,
respectively,
\[
  \bigoplus_{|J|=p}\Omega^\bullet_{A[1/s,1/f_J]/\C},
  \qquad
  \bigoplus_{|J|=p}\Omega^\bullet_{B[1/g_J]/\C}.
\]
Use the negative of the ordinary alternating \v Cech differential,
including on the augmentation. This amounts to conjugating column
$p$ by $(-1)^p$ and agrees with the relative sign of
Section~\ref{sec:fusion}. Denote this differential by
$\partial_{\check C}$ and totalize by $D=\partial_{\check C}+(-1)^p d$.
The complexes compute de Rham cohomology with supports in
$T^\times$ and $T_0$ by localization and the affine covers of the
complements by the principal opens.

For $g_J\ne0$, expansion at $s=0$ sends coefficients in the
$J$-summand into $B[1/g_J](\!(s)\!)$. Write an expanded form as
$u(s)+ds\wedge v(s)$ with $u,v$ horizontal in $s$. Define
\[
  R_J\bigl(u(s)+ds\wedge v(s)\bigr)=(-1)^p[s^{-1}]v(s),
\]
and set $R_J=0$ if $g_J=0$. Since
\[
 d(u+ds\wedge v)=d_xu+ds\wedge(\partial_su-d_xv),
 \qquad [s^{-1}]\partial_su=0,
\]
the unsigned residue anticommutes with $d$. It commutes with
restriction, and the sign $(-1)^p$ reverses on every \v Cech
arrow. Thus $DR+RD=0$.

\smallskip\noindent\emph{Localization and normal purity.}
Adjoin $s$ as the first equation, placing the normal localization
degree before the old \v Cech degree. The support complex for
$T_0$ in $M$ is the homotopy fiber of restriction from the support
complex for $T$ in $M$ to that for $T^\times$ in $M^\times$.
For fixed $J$ put $A_J=A[1/f_J]$. Localization at $s$ is injective
on the ambient forms. Thus the two-term normal localization has
only the quotient
\[
 \Omega^\bullet_{A_J[1/s]/\C}/\Omega^\bullet_{A_J/\C}
\]
in normal \v Cech degree one. For every $h\ge1$ we have
\[
          A_J/s^h A_J\simeq B[1/g_J][s]/(s^h).
\]
Indeed $f_J$ and $g_J$ differ by a nilpotent modulo $s^h$, so
inverting either inverts the other. For $g_J=0$ the quotient
vanishes. Taking the union of $s^{-h}A_J/A_J$ identifies the
quotient of forms with finite Laurent principal parts in each
form degree.

The normal de Rham differential pairs $s^m$ with $ms^{m-1}ds$
for $m<0$, leaving only $s^{-1}ds$. In normal \v Cech degree one
and original column $p$, the normal part of the total differential
is $(-1)^{p+1}d_s$. For a horizontal form $\beta$ independent of
$s$, put
\[
 H(s^k ds\wedge\beta)=(-1)^{p+1}\frac{s^{k+1}}{k+1}\,\beta
 \qquad(k\le -2),
\]
and set $H$ to zero on horizontal terms and on $(ds/s)\wedge\beta$.
Then $DH+HD=1-\pi$, where $\pi$ retains the $(ds/s)\wedge\beta$
terms. The horizontal differential anticommutes with $H$ because
$ds$ is placed first. The \v Cech terms cancel because each arrow
increases $p$ by one and the coefficientwise contraction commutes
with further localization.

First perform the calculation for $M_0\subset M$ alone. The inclusion
of the surviving complex is multiplication by the algebraic normal
Thom class, the boundary of $ds/s$. Its degree two consists of one
normal form degree and one normal \v Cech degree. Applying supports
in $T$ by the original augmented \v Cech complex gives the same
purity isomorphism with supports in $T_0$. Moving the normal
one-form past the $p$ old columns contributes $(-1)^p$. Hence the
localization boundary followed by inverse Thom, in the coordinates
$\Res_0(ds/s)=1$, is precisely $R$. It induces
\[
 H^{2n+1-i}_{T^\times,\dR}(M^\times)
       \longrightarrow H^{2n-i}_{T_0,\dR}(M_0).
\]
In the unit-period convention of \eqref{eq:ambient}, the Thom
generator is divided by $2\pi\ii$. Thus the Borel--Moore boundary
in these coordinates is $2\pi\ii R$. Purity here concerns the
ambient normal line, so the calculation applies to singular or
nonreduced fibers as well.

\smallskip\noindent\emph{The fusion formula.}
Let the separated input have fiber homological degree $i$ after
exterior product and affine pullback. Represent its product with
$[\Gm]$, restricted to the factor as in Section~\ref{sec:fusion},
by a total cocycle $\eta$ of supported degree $2n-i$ on $M^\times$.
In column $p$ left multiplication by the angular form is
$(-1)^p\theta_s\wedge-$. For $g_J\ne0$ write
$\eta_J=u_J(s)+ds\wedge v_J(s)$ after expansion. We get
\[
    2\pi\ii R_J\bigl((-1)^p\theta_s\wedge\eta_J\bigr)
                   =[s^0]u_J(s).
\]
Both the column signs and the two period factors cancel. The
horizontal constant terms therefore form a cocycle, and a change of
representative by a coboundary changes the output by a coboundary.
This proves \eqref{eq:ct}.

Suppose the whole punctured and closed fibers have identifications
\[
 T^\times\simeq\Gm\times Y_1\times Y_2\times\A^{e_{\rm in}},
 \qquad T_0\simeq Y_0\times\A^{e_{\rm out}}
\]
compatible with the endpoint morphisms as in
\cite[Lemma~10.9(i)--(ii), equation~(114)]{LM}. Let
$p_{\rm in},p_{\rm out}$ forget the additional affine coordinates
on the respective fibers. For homological inputs $\alpha,\beta$
of degrees $a,b$ choose any cocycle $\eta$ lifting
$p_{\rm in}^{!}(\alpha\boxtimes\beta)$ at $s=1$. The product on
these factors is
\[
    (p_{\rm out}^{!})^{-1}\big[\big([s^0]u_J(s)\big)_J\big].
\]
The input fiber degree is $i=a+b+2e_{\rm in}$ and the output
degree on $Y_0$ is $i-2e_{\rm out}$. On each index locus the relation
$\delta_0+e_{\rm out}=\delta_1+\delta_2+e_{\rm in}$ makes the
normalized cohomological degree additive. In parity the two affine
shifts are even. Under the compatible global finite-model hypotheses
of \cite[Lemma~10.9(iii) and Proposition~10.10]{LM} this computes
the pole-stage product.

\smallskip\noindent\emph{Change of coordinates and descent.}
The identification with cap, localization and inverse purity gives
independence on cohomology of the equations, the ambient embedding
and the finite-factor refinements. On cochains a change of ambient
coordinates can require an overlap homotopy. For example, cover
$T=\A^1_s\times\A^1_x$ twice by itself and use $x=y+s$ on the second
chart. The support is the whole ambient space. The closed form
$\eta=d(x^2/s)$ on $T^\times$ agrees exactly on the overlap, so it
defines a descent cocycle with zero higher entries. Its horizontal
constant term in $x$ is zero, whereas
\[
    d\bigl((y+s)^2/s\bigr)
       =(2y/s+2)\,dy+(1-y^2/s^2)\,ds
\]
has horizontal constant term $2\,dy$. Since $x=y$ on the central
overlap, applying constant terms to the entries alone violates the
overlap cocycle equation. The discrepancy is exact, with primitive
$2y$.

To use supported models on a full atlas, start with the coherent
diagram of cap and boundary arrows of Section~\ref{sec:fusion}.
For each factor the calculation above identifies the constant-term
map with its arrow in the derived category. Over a field equality
on cohomology detects equality of individual derived maps, and the
same holds for periodic complexes over the graded field
$\Lambda_\C$. After identifying sources and targets, choose
homotopies witnessing these equalities. They give equivalences in
the arrow $\infty$-category. We transport the coherent diagram
along these equivalences and then totalize. Indeed, in the
quasicategory model restriction of diagrams to the discrete set of
vertices is a categorical fibration, since the inclusion of that
set is a monomorphism. It therefore lifts the chosen equivalences
of arrows at the vertices, transporting the comparison homotopies
on edges and on all longer strings as well. One can choose cochain
representatives of the resulting morphism together with its source
and target as in \cite[Proposition~A.2(ii)]{LM}.

Write $\Psi$ for the totalized arrow. With $V=C_P\otimes C_Q$
as in \eqref{eq:ends}, duality identifies its source with
$D_{\BM}(\Gm)[-2]\otimes V^\vee$, where
$V^\vee=B_P^{\dR}\otimes B_Q^{\dR}$.
The fusion map \eqref{eq:fusion-def} is the composite
\[
 V^\vee \xrightarrow{\ [\Gm]\boxtimes-\ }
 D_{\BM}(\Gm)[-2]\otimes V^\vee
 \xrightarrow{\ \Psi\ } B_{P+Q}^{\dR}.
\]
Indeed, $[\Gm]$ has degree $-2$ before the shift. After this
exterior product, the angular cap and boundary give precisely
the dual of $(\lambda\otimes 1)\partial_c$ by
Section~\ref{subsec:inward-ray}. In parity we extend the base
factor to $\Lambda_\C$.

\smallskip\noindent\emph{Order of the computation.}
Write a horizontal coefficient as $s^{-h}a(s,x)/f_J(s,x)^e$, where
$h,e\ge0$ and $a\in B[s]$. For $g_J\ne0$ its constant term is
\[
   [s^h]\,a(s,x)g_J^{-e}
   \left(1+\frac{f_J(s,x)-g_J}{g_J}\right)^{-e}.
\]
The binomial expansion can be truncated modulo $s^{h+1}$. A common
denominator gives the same bound for a finite sum. A summand with
$g_J=0$ has zero target. The bound concerns the numerator and
denominator of a given representative in the chosen support complex.
Transition homotopies in a descent computation require separate
choices.

For example, consider the two sections
$T=(x^2-s^2=0)\subset\A_s^1\times\A_x^1$. Over $\Gm$ their
fundamental classes are represented in support \v Cech degree one
by $(2\pi\ii)^{-1}d\log(x-s)$ and $(2\pi\ii)^{-1}d\log(x+s)$.
Their horizontal constant terms both equal $(2\pi\ii)^{-1}dx/x$.
Thus specialization from the two generic points to the doubled
origin has matrix $(1\ \ 1)$ on degree-zero homology. The total
generic fundamental class maps to twice the class of the reduced
origin.

\section{Logarithmic complexes on the closed faces}\label{sec:faces}

As in Section~\ref{sec:betti-recall}, let $A=\sum_j k_jD_j$.
In the volume grading put $\operatorname{div}_M(\Omega)=-\sum_j a_jD_j$.

\begin{definition}[Contact weight and volume shift]\label{def:contact-degrees}
A contact vector $\vv=(v_j)_{j\in I}\in\Z_{\ge0}^I$ records the orders along the boundary components. Its support and contact weight, and (when a volume form is chosen) its volume shift, are
\[
 J(\vv)=\{j:v_j>0\},\qquad
 w(\vv)=\sum_{j\in I}k_jv_j,\qquad
 \mu(\vv)=2\sum_{j\in I}(1-a_j)v_j .
\]
\end{definition}

\begin{definition}[Normal torus bundle]\label{def:normal-torus}
For $J\subset I$ put $D_J=\bigcap_{j\in J}D_j$, with $D_\varnothing=M$, and $D_J^\circ=D_J\setminus\bigcup_{i\notin J}D_i$. The normal torus bundle $N_J^\times\to D_J^\circ$ is the fiber product over $D_J^\circ$ of the normal lines $N_{D_j/M}|_{D_J^\circ}$, $j\in J$, with their zero sections removed. In particular $N_\varnothing^\times=X$.
\end{definition}

For each closed stratum $D_J$ consider the restricted logarithmic de Rham complex
\[
 K_J=\Omega_M^\bullet(\log D)\otimes_{\cO_M}\cO_{D_J}
\]
with its induced differential. We use the contact notation and normal torus bundles of Definitions~\ref{def:contact-degrees} and~\ref{def:normal-torus}.

\begin{theorem}[Logarithmic forms on the contact page]\label{thm:faces}
The contact $E_1$ page is the direct sum of the spaces
$\HH^r(D_{J(\vv)},K_{J(\vv)})t^{\vv}$ of contact weight $w(\vv)$. Such a summand has degree $r+\mu(\vv)$ in the volume grading and parity $\bar r$ in the parity grading. To multiply the $\uv$- and $\vv$-summands, restrict both factors to $D_{J(\uv)\cup J(\vv)}$, take their wedge product and add the contact vectors. On the $\vv$-summand rotation is induced by
\begin{equation}\label{eq:contact-bv}
      2\pi\ii\sum_{j\in J(\vv)}v_j\,\iota_j ,
\end{equation}
where $\iota_j$ is the degree $-1$ derivation of $K_{J(\vv)}$ that takes $d\log x_j$ to $1$, the other boundary generators to $0$, and regular one-forms to $0$. Here $x_j$ is any local equation for $D_j$. For the Hodge filtration $F_{\rm Hdg}$ on the normal torus cohomology one has
\begin{equation}\label{eq:coherent}
 \gr_{F_{\rm Hdg}}^a H^{a+b}_{\dR}(N_J^\times)
       \cong H^b(D_J,K_J^a).
\end{equation}
\end{theorem}

\subsection{Restriction to a face}
Let $\rho:M^{\log}\to M^{\rm an}$ be the real oriented blowup of the SNC boundary. Set $S_J=\rho^{-1}(D_J)$ and let $S_J^\circ=\rho^{-1}(D_J^\circ)$. The latter is a product of normal unit circle bundles over $D_J^\circ$. Boundary collars give $S_J^\circ\hookrightarrow S_J$ as a homotopy equivalence. The face maps on the contact page are induced by the inclusions $S_L\hookrightarrow S_J$ for $J\subset L$ \cite[Lemmas~2.1 and~11.7]{LM}.

The logarithmic differential preserves the ideal of $D_J$ because $dx_j=x_jd\log x_j$. Thus $K_J$ is a complex of sheaves of commutative differential graded $\C$-algebras, and restriction gives a morphism $K_J\to K_L$ on the smaller stratum. Write $i_J:D_J^{\rm an}\hookrightarrow M^{\rm an}$. The quotient
\[
 i_J^{-1}\Omega^\bullet_{M^{\rm an}}(\log D)\longrightarrow K_J^{\rm an}
\]
is a quasi-isomorphism. In a polydisc with boundary coordinates $x_i$, expand coefficients in the variables $x_j$, $j\in J$, while retaining the logarithmic generators. The kernel consists of the terms of positive total order in those variables. On its part of order $l>0$, contraction with $\sum_{j\in J}x_j\partial/\partial x_j$ divided by $l$ is a contracting homotopy by Cartan's formula. Division by these positive integers preserves convergence on smaller polydiscs. The quotient map itself is canonical.

Logarithmic de Rham comparison identifies $\Omega^\bullet_{M^{\rm an}}(\log D)$ with $R\rho_*\C$, compatibly with cup products \cite{DeligneII,KN}. Indeed $Rj_*\C_X=R\rho_*\C_{M^{\log}}$ for the interior inclusion, as a sufficiently small corner neighborhood and its interior have the same cohomology. Proper base change for $\rho$ then identifies $i_J^{-1}R\rho_*\C$ with the direct image from $S_J$. Comparison of algebraic with analytic hypercohomology on the proper stratum $D_J$ follows by coherent GAGA termwise in the spectral sequence of the complex. All quotient and base-change arrows are natural for a second restriction $J\subset L$. We obtain the simultaneous identifications
\begin{equation}\label{eq:face-comparison}
         \HH^r(D_J,K_J)\simeq H^r(S_J;\C)
                       \simeq H^r(N_J^\times;\C)
\end{equation}
and their product compatibility. The last map uses radial retraction to $S_J^\circ$. With the contact grading of \cite[Definition~2.2 and Theorem~1.2]{LM}, restriction to $D_{J\cup L}$ and wedge therefore give the product of Theorem~\ref{thm:faces}. If the intersection is empty, the resulting group is zero.

\subsection{Normal tori and contraction}
There is also an algebraic compactification for each summand in \eqref{eq:face-comparison}. Write $L_j=N_{D_j/M}|_{D_J}$, and consider
\[
 p:Q_J=\prod_{D_J,\,j\in J}\Pj(\cO\oplus L_j)\longrightarrow D_J .
\]
Here the notation denotes the fiber product over $D_J$. Take as boundary $B_J$ all zero and infinity sections and the preimage of $D_J\setminus D_J^\circ$. Then $Q_J\setminus B_J=N_J^\times$, $Q_J$ is smooth proper, and $B_J$ has simple normal crossings. In a local frame let $c_j$ denote the normal fiber coordinate given by the local equation $x_j$. The identification $d\log x_j\mapsto d\log c_j$ for $j\in J$, with all other logarithmic base forms pulled back, gives an isomorphism of vector bundles
\[
 p^*K_J^a\simeq \Omega^a_{Q_J}(\log B_J).
\]
Replacing $x_j$ by $u x_j$ replaces $c_j$ by $(u|_{D_J})c_j$
and adds $d\log(u|_{D_J})$ to both generators. At infinity the
generator is $-d\log(1/c_j)$. This proves gluing. Since $p_*\cO=\cO$
and $R^bp_*\cO=0$ for $b>0$, termwise pushforward recovers
$K_J^\bullet$, with its differential by the local description.

To compare this identification with \eqref{eq:face-comparison},
take the simultaneous zero section $D_J\to Q_J$. The coordinate
changes just computed identify the log structures on $D_J$ induced
by $(M,D)$ and by $(Q_J,B_J)$, including the remaining boundary
coordinates from the base. On log forms, restriction to this section
inverts the termwise pushforward identification. On log Betti spaces
the inverse image of the section is $S_J$ and is a deformation
retract of $Q_J^{\log}$, by contracting each compactified radial
interval to zero using a Hermitian metric on $L_j$.
Locally the two induced idealized log charts have the same
boundary generators, with those indexed by $J$ sent to zero in
$\cO_{D_J}$. Functorial log de Rham comparison
\cite[Theorem~(0.2)(2)]{KN} therefore gives the same map as
\eqref{eq:face-comparison}.

Deligne's logarithmic Hodge--de Rham degeneration for $(Q_J,B_J)$
\cite[Corollary~(3.2.13)(ii)]{DeligneII} gives \eqref{eq:coherent}.
Summing the coherent dimensions for $a+b=r$ gives the ordinary
contact Betti number in degree $r$.

On $N_J^\times$ source rotation multiplies $c_j$ by $\lambda^{v_j}$. This action extends to the projective bundles and fixes their base. In its pullback, $d\log c_j$ becomes $d\log c_j+v_jd\log\lambda$. Expanding a wedge, with $d\log\lambda$ first, gives the coefficient $\sum v_j\iota_j$. For a \v Cech total complex with differential $\partial_{\rm \check C}+(-1)^b d$, the induced degree $-1$ operation on a \v Cech $b$-cochain is $(-1)^b\sum v_j\iota_j$. The derivations are intrinsic since contraction kills a change of frame $d\log(u|_{D_J})$. The angular coefficient convention of Section~\ref{sec:fusion} contributes $2\pi\ii$. Rotation on the first page of \cite[Proposition~12.16]{LM} is exactly the action on these leading normal coordinates. This proves \eqref{eq:contact-bv} and Theorem~\ref{thm:faces}.

\subsection{Rotation on the normal circle bundle}
\begin{corollary}[Rotation on the normal circle bundle of a smooth ample boundary]\label{cor:ample}
Suppose $D$ is smooth, connected and ample. Let $p:S\to D$ be the unit circle bundle of the normal line bundle $N_{D/M}$, oriented by the positive normal circle. For each $m\ge1$, the contact-order-$m$ summand of the $E_1$ page is $H^*(S;\C)t^m$. On its coefficient space $H^r(S;\C)$ the BV operator induced by source rotation is
\[
 \Delta_m=m\,p^*p_! : H^r(S;\C)\longrightarrow H^{r-1}(S;\C),
\]
where $p_!$ denotes integration over the oriented circle fibers.

Set $d=\dim_\C D$ and let
\[
 P^d(D)=\ker\!\left(c_1(N_{D/M})\smile-:
 H^d(D;\C)\longrightarrow H^{d+2}(D;\C)\right)
\]
be the middle primitive cohomology of $D$ for the normal polarization. The operator $\Delta_m$ vanishes unless $r=d+1$. In that degree the maps
\[
 H^{d+1}(S;\C)\xrightarrow[\sim]{p_!}P^d(D)
                 \xrightarrow[\sim]{p^*}H^d(S;\C)
\]
identify $\Delta_m$ with $m\,\mathrm{id}_{P^d(D)}$.
\end{corollary}
\begin{proof}
Integration over the positive normal circle uses $p_!(\theta\wedge p^*v)=v$ locally for an angular form $\theta$ of period one. The angular coefficient of the fiber action is $p^*p_!$. To see this, identify $S^1\times S$ with $S\times_D S$ by $(\lambda,x)\mapsto(\lambda x,x)$ and use fiber integration in the first variable. The weight-$m$ action multiplies the coefficient by $m$.

Write $e=c_1(N_{D/M})$, an ample class, and $L=e\smile-$. The Gysin sequence factors the map on coefficient degree $r$ through
\[
 H^r(S)\xrightarrow{p_!}\ker(L:H^{r-1}(D)\to H^{r+1}(D))
 \longrightarrow H^{r-1}(D)/L H^{r-3}(D)
 \xrightarrow{p^*}H^{r-1}(S).
\]
For $r-1<d$ the kernel vanishes by hard Lefschetz. For $r-1>d$ the quotient vanishes by the same theorem. For $r-1=d$ the middle arrow identifies the primitive subspace with that quotient by the Lefschetz decomposition. Moreover $L:H^{d-1}(D)\to H^{d+1}(D)$ is an isomorphism. Exactness now makes $p_!$ and the final $p^*$ isomorphisms in the indicated degrees. This proves the assertion with its stated orientation.
\end{proof}

\section{Mixed Hodge structures and variation}\label{sec:hodge}

\subsection{The pole stages of a fixed variety}\label{sec:hodge-fixed}

We prove Theorem~\ref{thm:weights} in the volume grading. All constant mixed Hodge modules below
are in the ordinary cohomological normalization, so their rational
realizations are unshifted constant sheaves.

\smallskip\noindent\emph{The pole stages.}
Retain the Hodge structures throughout Section~\ref{sec:stages}.
For a finite factor $g:Y\to S$ of relative index $\delta$ we used
$g_!\Q_Y(\delta)[2\delta]$, with smooth trace for comparisons
and compact-support restriction for closed cuts. In particular,
\eqref{eq:delta} gives the twist and shift required for the trace.
The equivalences for refinements of a single chart were proved
in the bounded Hodge category using conservativity of rational
realization \cite[Theorem~0.1]{Saito}. The resulting coherent
diagrams include the localization triangles. By the finite
stratification argument there, the complex for each pole stage
or binary family lies in $D^b(\operatorname{MHM}(S))$.

At a point, take the dual of the compact-support complex at each pole
stage and denote it by $B_P^{\rm H}$. It is a bounded complex of
mixed Hodge structures. Its rational realization is the pole
complex of \cite[Definition~3.18 and Corollary~9.2(i)]{LM} by compatibility of realization with the
normalized trace and localization. Dualizing the maps to lower
compact-support stages and taking the filtered colimit gives
\[
               \LH^n_{\Omega}(X;\Q)
                  =\mathop{\rm colim}_P H^n(B_P^{\rm H})
                  \qquad\text{in }\operatorname{Ind}(\operatorname{MHS}).
\]
Here filtered colimits are exact. Each image of $H^n(B_P^{\rm H})$
in the colimit is a finite-dimensional mixed Hodge structure. This
constructs the contact filtration by subobjects.

\smallskip\noindent\emph{Multiplication and rotation.}
Let $E$ be the compact-support Hodge complex on $\A^1$ of a binary
collision. Write $i_a$ for the point $s=a$ and $j$ for the
inclusion of $\Gm$. The source-coordinate factorization in
\cite[Lemma~9.4(iii)]{LM} gives $j^*E$ as the constant complex with fiber $V$,
the tensor product of the two compact-support input stages. Indeed,
the factorization is an algebraic isomorphism of presentations, and
the smooth and affine comparisons just constructed respect products.
The restriction
\[
               R\Gamma(\A^1,E)\longrightarrow i_0^*E
\]
is an isomorphism in $D^b(\operatorname{MHS})$. Its fiber is
$R\Gamma(\A^1,j_!\underline V)$, which vanishes by localization
for $\underline V_{\A^1}$ and homotopy invariance of $\A^1$.
Restriction to $s=1$ after the inverse is thus a Hodge morphism
$i_0^*E\to V$. Restricting this diagram analytically to the closed
positive half-ray identifies it with the restriction defining dual
fusion in \cite[Lemma~10.2 and Definition~10.4]{LM}. Dualizing and applying the K\"unneth isomorphism gives morphisms of mixed Hodge structures
\[
 H^i(B_P^{\rm H})\otimes H^j(B_Q^{\rm H})
          \longrightarrow H^{i+j}(B_{P+Q}^{\rm H}).
\]
The two input twists combine as $\Q(\delta_1)\otimes\Q(\delta_2)=\Q(\delta_1+\delta_2)$, precisely the normalization of the separated family. Restriction to a fiber has degree and twist zero. Thus the displayed Hodge morphism realizes pole-stage fusion with its original grading.

On a smooth arc-jet factor $Y$ the volume index is $\dim Y$. Thus $\mathbb D_Y(\Q_Y(\dim Y)[2\dim Y])=\Q_Y$, and the arc-jet affine bundles identify $H^0(B_0^{\rm H})$ with $H^0(X;\Q)$ in mixed Hodge structures. Pullback of $1$ along $X\to\operatorname{Spec}\C$, followed by the arc-stage map, gives the unit $\Q(0)\to F_0L^0$.

The product maps commute with the pole inclusions. Since tensor products of rational mixed Hodge structures are exact, passage to images gives $F_PL^i\otimes F_QL^j\to F_{P+Q}L^{i+j}$. Taking filtered colimits gives fusion on $L^*$. Associativity, graded commutativity and the unit identities follow from the corresponding rational identities in \cite[Theorem~11.1]{LM} by faithfulness of rational realization on cohomology. In particular
\[
 W_a L^i\cdot W_b L^j\subset W_{a+b}L^{i+j},\qquad
 F_{\rm Hdg}^a L^i_{\C}\cdot F_{\rm Hdg}^b L^j_{\C}
          \subset F_{\rm Hdg}^{a+b}L^{i+j}_{\C},
\]
where $L^i_{\C}=L^i\otimes_\Q\C$ is identified with de Rham loop cohomology by Theorem~\ref{thm:comparison}.

For rotation use the algebraic automorphism
$(\lambda,\gamma)\mapsto(\lambda,\gamma(\lambda t))$ of the constant
pole family over $\Gm$. Transporting its charts and comparing on
common refinements as in \cite[proof of Proposition~12.4]{LM} preserves the relative volume
index. On dual compact-support complexes it gives the rotation
comparison over $\Gm$. Canceling the base dualizing factor
$\Q_{\Gm}(1)[2]$ and taking sections gives the coaction on each
stage. Compose it with the canonical truncation
$R\Gamma(\Gm,\Q)\to H^1(\Gm;\Q)[-1]=\Q(-1)[-1]$
on the first factor. On cohomology this gives
\[
          H^n(B_P^{\rm H})\longrightarrow H^{n-1}(B_P^{\rm H})(-1).
\]
The rational generator evaluating to $1$ on the counterclockwise
circle identifies its underlying operator with $\Delta$ of
\cite[Definition~12.5 and Proposition~12.14(i)]{LM}. Thus the
untwisted operator lowers weights by two on weight-graded pieces.
Since the coaction preserves the pole cuts, this construction on
complexes is compatible with localization and induces the
Tate-twisted operator on every page and on the filtered colimit.
The BV identity on cohomology follows by faithfulness from the
rational identity \cite[Theorem~1.1]{LM}, with the same twist on
each term.

\smallskip\noindent\emph{The first page and the differentials.}
Fix a contact vector $\vv$, put $J=J(\vv)$ and $m=\mu(\vv)$. On a smooth contact-jet factor $Y$
of dimension $d$ the index formula in \cite[Proposition~3.21]{LM} is $\delta=d+m/2$.
Smooth duality gives
\[
         \mathbb D_Y\!\left(\Q_Y(\delta)[2\delta]\right)
              \simeq(\mathbb D_Y\Q_Y)(-\delta)[-2\delta]
              \simeq\Q_Y(-m/2)[-m].
\]
For the algebraic identification of the layer, use
\cite[Propositions~3.7--3.8]{LM}. On a finite cover by SNC
coordinate charts, retain a common jet order at least $\max_i v_i$
on the charts and all their intersections. After reduction the
contact factors then form the open-cover nerve of the corresponding
global contact jet. The projections to the leading normal
coefficients are locally trivial affine fibrations in these charts.
Homotopy invariance and descent thus identify the cohomology of
this jet with that of $N_J^\times$ via pullback, in mixed Hodge
structures. These agree with Deligne's by
\cite[Corollary~4.3]{SaitoComplexes}. Summing the terms of
contact weight $-p$ in total degree $p+q$ gives
\eqref{eq:contact-mhs}.

\smallskip\noindent\emph{Products and convergence.}
Put $B_{-1}^{\rm H}=0$ and
$A_P=\operatorname{cofib}(B_{P-1}^{\rm H}\to B_P^{\rm H})$.
The two restrictions of fusion to one lower input stage agree
on the common lower corner by the coherent comparisons for closed
pole cuts. Hence there is a map from the homotopy pushout
\[
  (B_{P-1}^{\rm H}\otimes B_Q^{\rm H})
   \underset{B_{P-1}^{\rm H}\otimes B_{Q-1}^{\rm H}}{\sqcup}
  (B_P^{\rm H}\otimes B_{Q-1}^{\rm H})
     \longrightarrow B_{P+Q-1}^{\rm H}
\]
over $B_P^{\rm H}\otimes B_Q^{\rm H}\to B_{P+Q}^{\rm H}$.
Taking cofibers gives $A_P\otimes A_Q\to A_{P+Q}$ by exactness
of tensor product. This yields the Hodge product on $E_1$.
Localization gives an exact couple in mixed Hodge structures.
The rational Leibniz identities \cite[Theorem~1.2]{LM} hold in
this category by faithfulness, so kernels and quotients give
the products and differentials on the successive pages.

To identify the limit in mixed Hodge structures,
fix $P,k$ and set $V_P=H^k(B_P^{\rm H})$, with symbol
$b_P:V_P\to H^k(A_P)$. For $r>P$ the exact couple gives
\[
 E_r^{-P,k+P}
   =\operatorname{im} b_P\big/
       b_P\bigl(\ker(V_P\longrightarrow V_{P+r-1})\bigr).
\]
Indeed, the cycle condition then requires a lift through all the
lower stages, so the cycles are precisely $\operatorname{im} b_P$.
The boundaries are the symbols of classes killed by stage $P+r-1$,
by the exact sequence of the pair of stages $P,P+r-1$.
The increasing kernels stabilize in the finite-dimensional source,
with union $\ker(V_P\to L^k)$. Since
$\ker b_P=\operatorname{im}(V_{P-1}\to V_P)$, the stable quotient
is $\gr_P^F L^k$ in mixed Hodge structures, compatibly with products
and rotation. The filtration is exhaustive by construction.

For any bidegree write $W(p,q)$ for the set of weights occurring
in its $E_1$ term in \eqref{eq:contact-mhs}. Strictness implies that
$d_a:E_a^{p,q}\to E_a^{p+a,q-a+1}$ vanishes whenever
$W(p,q)\cap W(p+a,q-a+1)=\varnothing$, since each later term is a
subquotient of its first-page term. These sets can sometimes be
bounded without computing the cohomology. The smooth variety
$N_J^\times$ has weights between $r$ and $2r$ in $H^r$
\cite{DeligneIII}. Thus a nonzero contact summand in total degree
$n=r+m$ has weights in $[n,2n-m]$. In particular if all first-page
terms of total degree $n$ are pure of weight $f(n)$ and
$f(n)\ne f(n+1)$ whenever both degrees occur, the sequence
degenerates at $E_1$. For a logarithmic volume with
$\operatorname{div}(\Omega)=-D$ all the shifts $m$ vanish, so
purity of weight $2r$ in each $H^r(N_J^\times;\Q)$ suffices.

\subsection{Variation over a smooth base}\label{sec:hodge-family}
\begin{proof}[Proof of Theorem~\ref{thm:variation}]
Work on a connected component of $T$ and put $d=\dim T$. For $t\in T$ write $i_t:\{t\}\hookrightarrow T$.
By \cite[Lemma~14.4(i)--(iii)]{LM}, the relative pole
stages have compatible algebraic finite-factor presentations with
volume indices relative to $T$ which restrict to those of $\Omega_t$.
Use a finite affine cover of $T$. On intersections the common
refinements of Section~\ref{sec:stages} supply the comparisons
and their higher compatibilities, so Zariski descent glues the
constructions. On a factor $g:Y\to T$ of index $\delta_{Y/T}$
take $g_!\Q_Y(\delta_{Y/T})[2\delta_{Y/T}]$.
The normalized trace descent above gives compact-support complexes
$\mathcal C_P\in D^b(\operatorname{MHM}(T))$ and the arrows
$\mathcal C_{P+1}\to\mathcal C_P$. Boundedness follows as before
from the finite filtrations by nice strata. Proper-support base change
on the factors and compatibility of the indices with restriction identify
$i_t^*\mathcal C_P$ with the compact-support Hodge complex of the
pole stage at $t$, compatibly with localization. The rational
realizations are the perfect locally constant complexes of
\cite[proof of Theorem~14.3, Step~3]{LM}.

Since $\mathbb D_T\Q_T=\Q_T(d)[2d]$, the dual with values in
$\Q_T$ is $\mathcal B_P=(\mathbb D_T\mathcal C_P)(-d)[-2d]$.
The natural map
$i_t^*\mathcal B_P\to(i_t^*\mathcal C_P)^\vee$ is an isomorphism
on rational realizations by local constancy and finite-dimensional
duality, hence an isomorphism of Hodge complexes. In ordinary degree
$k$, the local system $\mathcal H^k(\operatorname{rat}\mathcal B_P)$
shifted by $[d]$ underlies the perverse cohomology module
\({}^{p}\!H^{k+d}(\mathcal B_P)\).
This is a smooth mixed Hodge module. By
\cite[Theorem~3.27 and the following remark]{Saito}, it corresponds
to a graded-polarizable admissible rational variation $\mathbb V_P^k$.
On smooth perverse modules $i_t^*[-d]$ is exact, so the spectral
sequence of perverse truncations for the fiber has only one row.
Consequently $(\mathbb V_P^k)_t=H^k((i_t^*\mathcal C_P)^\vee)$
with precisely the mixed Hodge structure of
Section~\ref{sec:hodge-fixed}. The pole maps induce morphisms of
variations. For fixed $P,k$, the increasing kernels of
$\mathbb V_P^k\to\mathbb V_Q^k$, $Q\ge P$, stabilize since they are
subvariations of a finite-rank local system on a connected base. Thus
$F_P^{\rm cont}\mathbb L^k$, the image of $\mathbb V_P^k$ in the
ind-variation $\mathbb L^k=\varinjlim_Q\mathbb V_Q^k$, is a
finite-rank quotient variation with the asserted fibers.

The relative fusion maps at pole bounds $P,Q$, the arc-stage unit,
and the rotation maps are morphisms of rational local systems by
\cite[proof of Theorem~14.3, Step~4]{LM}. Use the positive angular generator to
identify the rational line underlying $\Q(-1)$ in the rotation
target. By the finite-stage construction in Section~\ref{sec:hodge-fixed}, each fiber map is a morphism
of mixed Hodge structures with its indicated twist. A flat map
of rational local systems with this property preserves the weight
sub-local systems. Its holomorphic extension preserves the Hodge
filtration subbundles, as may be tested on every fiber. It is
therefore a morphism of variations. The operations pass to
the contact images and their filtered colimit with the stated algebra
identities.

For the spectral sequence take the normalized duals of the finite-stage
localization triangles over $T$. Let $a_J:N_J^\times\to T$ be the
structural map of the normal torus bundle of
Definition~\ref{def:normal-torus} for the relative boundary, with
$N_\varnothing^\times=\mathcal X$. The order of $\Omega$ is constant
along each irreducible relative boundary divisor. If a label groups
disjoint divisors of different orders, separate them in the index
calculation and then sum the corresponding terms. On a smooth
contact-jet factor of relative dimension $e$ for $\vv$, the index
is $e+\mu(\vv)/2$. Smooth duality with the base normalization $(-d)[-2d]$ gives the constant complex on this factor with twist $-\mu(\vv)/2$ and shift $[-\mu(\vv)]$. The affine-jet projections to the leading normal coefficients thus identify the $\vv$-summand of the layer with
\[
 R(a_{J(\vv)})_*\Q_{N_{J(\vv)}^\times}
          (-\mu(\vv)/2)[-\mu(\vv)] .
\]
These direct images have locally constant rational cohomology by the
relative normal-face description in \cite[proof of Theorem~14.3, Steps~2--3]{LM}.
Thus the exact couple and its first page lie in admissible variations.
Their kernels and quotients give the subsequent pages and differentials.
The relative filtered fusion maps induce flat products on these
pages, and their fibers are the Hodge products of
Theorem~\ref{thm:weights}. The same fiberwise criterion makes the products and the Tate-twisted page operators morphisms of variations. Exact evaluation at $t$ gives the
contact spectral sequence there with its convergence to the contact
filtration.
\end{proof}

\section{Finiteness, torsion and top weights}\label{sec:hodge-structure}

We first prove uniform finite-page stabilization and finite
generation in both gradings. We then use those finiteness results
to bound the support of lower weights and identify torsion for
positive log Calabi--Yau pairs with maximal boundary.

\subsection{Boundary ray classes and finite generation}\label{sec:finite-generation}

The differential $d_r$ lowers contact weight by $r$ and raises
total degree by one. Write $e_i$ for the contact vector with
coordinate $1$ at $i$ and $0$ elsewhere.

\begin{lemma}\label{lem:ray-cycles}
Let $z_i$ be the ordinary constant $1$ in the $e_i$-summand of
$E_1$. Then $d_1z_i=0$, and on each subsequent page the class
induced by $z_i$ is a cycle, possibly zero.
\end{lemma}

\begin{proof}
In the volume grading, smoothness and \eqref{eq:contact-mhs}
give a lower bound of $k$ for the weights in total degree $k$.
The bound persists on each page by passage to subquotients.
The class $z_i$ has weight $\mu(e_i)$, equal to its degree.
Its differential vanishes by strictness for the weight filtration,
since the target has weights at least $\mu(e_i)+1$. The same
argument applies inductively to its image on every subsequent page.

\emph{The additive exact couple in parity.}
Unfold the rational exact couple of \cite[\S13.2 and Appendix~A.5]{LM},
placing the group of parity $\bar k$ in each integer degree $k$.
We give these copies mixed Hodge structures for which the connecting
maps from degree $k$ to degree $k+1$ are Hodge morphisms.
In degree $k$ the $\vv$-summand on the first page will be
\begin{equation}\label{eq:periodic-contact-mhs}
 \bigoplus_{\ell\in\Z}H^{k+2\ell}(N_{J(\vv)}^\times;\Q)(\ell).
\end{equation}
Translation from $k$ to $k+2$ thus introduces a Tate twist $(-1)$.
We need only the additive structure of this unfolded couple.

On each finite factor $Y$ use $\RG_c(Y,\mathcal P_Y)$, where
\[
 \mathcal P_Y=\bigoplus_{a\in\Z}\Q_Y(a)[2a]
     \quad\text{in }\operatorname{Ind}D^b(\operatorname{MHM}(Y)).
\]
As in Section~\ref{sec:hodge-fixed}, the constant object is in
ordinary cohomological normalization. For a smooth comparison
$g:Y'\to Y$ of relative dimension $e$, the arrow
$g_!\mathcal P_{Y'}\to\mathcal P_Y$ sends summand $a$ to summand
$b=a-e$ by the counit
\[
 g_!\Q_{Y'}(a)[2a]\simeq g_!g^!\bigl(\Q_Y(b)[2b]\bigr)
                 \longrightarrow \Q_Y(b)[2b].
\]
Apply this formula on the open and closed loci of constant relative
dimension. Closed pole restrictions preserve the index. Relative
dimensions add under composition, so transitivity and base change
of smooth trace give the coherent comparisons
\cite{Tubach,TubachStacks}.

For a refinement of two factors of the same chart, fix the target
index $b$. The bounded trace from index $b+e$ to $b$ is an equivalence
by the contractible-fiber calculation of Section~\ref{sec:stages}
and conservativity of bounded rational realization. Summing over
$b$ gives the refinement equivalence. After the finite affine
enlargement of Section~\ref{sec:stages}, the augmented
\'etale trace nerve has relative dimension zero, so its augmentation
is the direct sum of the ordinary descent equivalences. On the full
refinement diagram the arrows may change the index. We therefore
apply the descent construction of Section~\ref{sec:stages} to the
whole direct sums. Compact direct image and direct sums commute
with geometric realization, and termwise localization gives
localization triangles for the resulting compact stages
$C_P^{\mathrm{Tate}}$.

\emph{Comparison with the periodic complexes.}
Put $\Lambda=\Q[u,u^{-1}]$, $|u|=2$, and write $U$ for restriction
of scalars to $\Q$. Under rational realization identify the oriented
Tate generator in summand $a$ with $u^{-a}$. The change $a\mapsto a-e$
then gives the ordinary compact trace of degree $-2e$ multiplied by
$u^e$. This is adjoint to the inverse of the periodic purity
comparison $g^!K\simeq g^*K[2e]\xrightarrow{u^{-e}}g^*K$
of \cite[proof of Proposition~8.4]{LM}. Closed restrictions act
with multiplier $1$. These identifications respect composition
and base change. Both the ind-extension of rational realization at
a point and $U:D(\Lambda)\to D(\Q)$ preserve colimits, the latter
because it has a right adjoint. Hence rational realization of the
compact stages and their localization triangles gives the underlying
complexes and arrows of the periodic compact diagram
\cite[Definition~5.7 and Proposition~5.8]{LM}.

For a differential graded $\Lambda$-module $M$, extraction of the
coefficient of $u^0$ gives a natural isomorphism of complexes
\[
 U\operatorname{Hom}^\bullet_\Lambda(M,\Lambda)
    \xrightarrow{\ \sim\ }\operatorname{Hom}^\bullet_\Q(UM,\Q).
\]
In degree $k$ the inverse sends $\psi:M^{-k}\to\Q$ to the map
\[
 m\in M^j\longmapsto
 \begin{cases}
 u^r\psi(u^{-r}m), & r=(j+k)/2\in\Z,\\
 0, & j+k\text{ odd}.
 \end{cases}
\]
This map is graded $\Lambda$-linear since $u$ is even. Extraction
commutes with the dual differential $f\mapsto-(-1)^k f d_M$.
Splitting cycles and boundaries in the two parities and extending
by powers of $u$ splits off a contractible summand, so these Hom
complexes compute the derived duals. The natural coefficient map
therefore identifies the connecting maps with the usual signs
for dual complexes.

\emph{The contact layers.}
Take cohomology in ind-mixed Hodge structures by extending
cohomology on bounded objects through filtered colimits.
For a contact vector $\vv$ with nonempty stratum, choose a common
jet order on the SNC cover and its intersections as in
Section~\ref{sec:hodge-fixed} and \cite[Propositions~3.7--3.8]{LM}.
Let $Y$ be the resulting smooth global contact jet of dimension
$d$. All maps in its open-cover nerve have relative dimension zero.
Thus compact-support descent applies separately at each index $a$.
The compact-support complex of this layer is
\[
 C_{\vv}^{\mathrm{Tate}}\simeq
 \bigoplus_{a\in\Z}\RG_c(Y,\Q)(a)[2a].
\]
In $H^{-k}$ only the indices with $0\le -k+2a\le 2d$ contribute.
We can therefore dualize a finite sum. On each summand
Poincar\'e duality gives
\[
 \bigl(H_c^{-k+2a}(Y;\Q)(a)\bigr)^\vee
    \cong H^{k+2(d-a)}(Y;\Q)(d-a).
\]
A further jet projection of relative dimension $e$ acts by compact
trace from $(d+e,a+e)$ to $(d,a)$. Its dual is ordinary pullback,
preserving $\ell=d-a$. Pullback along the affine fibration from $Y$
to the leading normal coefficients gives \eqref{eq:periodic-contact-mhs}
by homotopy invariance. For $\vv=0$ the projection is evaluation
at the center. In degree $k=0$ the ordinary constant belongs to
the summand $\ell=0$.

Positivity of the $k_i$ bounds the number of contact vectors at
each pole stage. The localization sequences thus give finite-dimensional
cohomology in each degree of $C_P^{\mathrm{Tate}}$. In particular
$H^{-k}(C_P^{\mathrm{Tate}})^\vee$ is an ordinary mixed Hodge
structure. Dualizing the compact long exact sequences degree by
degree gives the unfolded exact couple by the comparison above.

Smoothness gives weights at least $k+2\ell-2\ell=k$ in
\eqref{eq:periodic-contact-mhs}. The constant $z_i$ in degree
zero has weight zero, whereas its target in degree one has
weights at least one. Taking kernels and quotients in mixed
Hodge structures preserves the bound. Strictness therefore
gives the asserted cycle property on every page, also in parity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-generation}]
Return to the multiplicative rational pages, taking the direct sum
over contact weights and all integer degrees or the two parities,
as appropriate. Let $R=\Q[Z_i:i\in I]$, with $Z_i$ of contact
weight $k_i$ and of the even degree of $z_i$. On each page let
$Z_i$ act by multiplication by the class induced by $z_i$.
Lemma~\ref{lem:ray-cycles} and the Leibniz rule make each $d_r$
$R$-linear and induce this same action on the next page. If a
ray class is a boundary, its action on the next page is zero.

On $E_1$, when $v_i>0$, multiplication by $Z_i$ is the identity
on coefficient cohomology from the $\vv$-summand to the
$(\vv+e_i)$-summand. Indeed, the support stays fixed and the
constant restricts to $1$ on every component by the common-face
formula of Theorem~\ref{thm:faces} and \cite[Lemma~11.7]{LM}.
Thus bases of the finitely many summands with $\vv\in\{0,1\}^I$
generate $E_1$ over $R$.

Write $E_r=\mathsf Z_r/\mathsf B_r$ as a subquotient of $E_1$,
starting with $\mathsf Z_1=E_1$ and $\mathsf B_1=0$. Take the
inverse images in $\mathsf Z_r$ of $\ker d_r$ and
$\operatorname{im}d_r$ to obtain $\mathsf Z_{r+1}$ and
$\mathsf B_{r+1}$, respectively. These are $R$-submodules with
\[
 \mathsf B_r\subseteq\mathsf B_{r+1}\subseteq
 \mathsf Z_{r+1}\subseteq\mathsf Z_r,\qquad
 \mathsf B_{r+1}/\mathsf B_r\cong\operatorname{im}d_r.
\]
Since $E_1$ is a finite module over the Noetherian ring $R$,
the ascending chain of $\mathsf B_r$ is eventually constant.
Hence all differentials vanish from a single page onward in every
contact weight and degree. The stable subquotient is finite over
$R$. Strong multiplicative convergence \cite[Theorem~1.2]{LM}
identifies it with $\gr_F L$, with $Z_i$ acting by the corresponding
ray symbol.

Lift each nonzero ray symbol to a homogeneous $t_i\in F_{k_i}L$
and put $t_i=0$ for the other rays. Lift a finite homogeneous set of
module generators to $b_j\in F_{p_j}L$. For $x\in F_PL$, express
its symbol as a linear combination of symbols of $t^{\vv}b_j$ with
$w(\vv)+p_j=P$. Subtracting these products leaves an element of
$F_{P-1}L$. Induction down to $F_{-1}L=0$ gives generation by the
$b_j$ over $\Q[t_i:i\in I]$. For $xs^P$ the same subtraction leaves,
when $P>0$, $s$ times an element of $F_{P-1}L\,s^{P-1}$. Thus the
$b_js^{p_j}$ generate $\operatorname{Rees}_F L$ over
$\Q[s,t_i s^{k_i}:i\in I]$.

In parity the polynomial image lies in $L^{\bar 0}$, so the even
generators give finiteness of $L^{\bar 0}$ over this image and the
odd generators give finiteness of $L^{\bar 1}$ over $L^{\bar 0}$.
In the integer grading put $g_i=\deg Z_i$. For each $c\in\Z$,
Dickson's lemma gives finitely many coordinatewise minimal
nonnegative solutions of $\sum_i g_iv_i=c$. Subtracting a minimum
below a given solution leaves a degree-zero vector. The nonzero
degree-zero vectors themselves have finitely many minimal elements,
and repeated subtraction of these terminates by decrease of the
total exponent. Thus $R^0$ is finitely generated and each $R^c$
is finite over $R^0$. The map $Z_i\mapsto t_i$ and the homogeneous
generators $b_j$ give a surjection of $R^0$-modules
\[
           \bigoplus_j R^{k-\deg b_j}\longrightarrow L^k,
           \qquad (a_j)_j\longmapsto\sum_j a_j(t)b_j.
\]
At $k=0$ this proves that $L^0$ is finite over the image of $R^0$,
hence finitely generated as a $\Q$-algebra. For every $k$ the same
surjection gives finiteness over $L^0$. Theorem~\ref{thm:comparison} and extension
of scalars to $\C$ give the de Rham assertions.
\end{proof}

\paragraph{Symplectic consequences.}
For the chosen comparison filtration, \cite[Theorems~1.1--1.2]{LF}
transports the finiteness assertions to $SH^*(X;\Q)$.
Finite generation of the ordinary ring requires only the ring
comparison; the Rees assertion uses the filtration, and finite-page
stabilization uses the spectral-sequence comparison. Compare
\cite[Theorem~5.30]{GP} for unit polarization coefficients and
connected strata, and \cite[Theorem~1.1]{PomerleanoFG} for the
finite-module statement over $SH^0$ in the affine log
Calabi--Yau setting.

\subsection{Torsion and top Hodge degree}\label{sec:torsion-weights}
We work under the hypotheses of Theorem~\ref{thm:torsion-weights}.
We first detect top Hodge classes by evaluating logarithmic forms
at zero-dimensional strata, which we call corners. We then bound
the support of the lower weights by counting contact vectors.
Neither argument requires the affine mirror to be smooth or normal.

\begin{lemma}[Evaluation at corners]\label{lem:corner-evaluation}
For every connected component $Z$ of $D_J$, including $M$ for
$J=\varnothing$, restriction gives an injection
\[
 H^0(Z,K_J^j|_Z)\ \lhook\joinrel\longrightarrow\
       \bigoplus_{\text{corners }c\in Z}
             \Omega_M^j(\log D)\otimes\C(c).
\]
Here $K_J^j=\Omega_M^j(\log D)|_{D_J}$ as in
Section~\ref{sec:faces}.
\end{lemma}

\begin{proof}
Every such $Z$ contains a corner. Indeed, the barycentric
subdivision of the boundary complex is pure of dimension $n-1$
by \cite[\S16]{LM}; a maximal face of smaller dimension would
give a smaller maximal simplex in the subdivision.
Write $B$ for the union of the further boundary components on $Z$.
Adjunction gives $K_Z+B\sim0$, and $(Z,B)$ is a smooth projective
SNC pair of maximal intersection.

For clarity, $Z$ is rationally connected. Otherwise its maximal
rationally connected fibration has a positive-dimensional
non-uniruled projective base \cite[Paragraph~18]{KollarXu}.
Choose a flag of consecutive closed strata from $Z$ to a corner.
By \cite[Proposition~19]{KollarXu} the first boundary divisor in
the flag dominates the base. Restrict the rational map to this
divisor and repeat, using adjunction at each step. Each successive
restriction is defined generically since the source is smooth and
the target proper. The corner would dominate the base, a
contradiction. Thus $H^0(Z,\Omega_Z^p)=0$ for $p>0$: pull a
form back to a dominant family of rational curves through a fixed
general point. On the product of the parameter space with $\Pj^1$
the pullback comes from the parameter space, and restriction to the
constant marked section is zero.

We argue by induction on $\dim Z$, starting at corners. A section
vanishing at the corners restricts to zero on every component of $B$
by induction, hence belongs to $H^0(Z,K_J^j|_Z(-B))$. For
$\dim Z>0$ the residue sequence
\[
 0\longrightarrow\Omega_Z^1(\log B)
  \longrightarrow K_J^1|_Z
  \longrightarrow \cO_Z^{\oplus |J|}\longrightarrow0
\]
is exact in SNC coordinates. Taking exterior powers and twisting
by $-B$ gives a filtration with quotients sums of
$\Omega_Z^p(\log B)(-B)\subset\Omega_Z^p$. There are no sections
for $p>0$ by the vanishing just proved, nor for $p=0$ since
$B\ne\varnothing$.
\end{proof}

\begin{proposition}[Support of the lower weights]\label{prop:weight-support}
For $s\geq1$ the support of $W_{2j-s}L^j$ in
$\operatorname{Spec}R$ has codimension at least
$1+\lceil s/2\rceil$. If $H^a(D_J^\circ;\Q)=0$ for
$a>\dim D_J^\circ$ on every nonempty open stratum, the bound
improves to $\max(2,s)$. In particular the latter bound applies
when all open strata are affine.
\end{proposition}

\begin{proof}
Call $2a-w$ the defect of a weight $w$ in degree $a$. Passing from a
smooth base to a punctured line bundle introduces no new defects:
by the Gysin sequence the new group in degree $a$ is an extension
of a subobject of $H^{a-1}(-1)$ by a quotient of $H^a$ of the base.
Apply this successively to $N_J^\times\to D_J^\circ$.

Let $b=\dim Z=n-|J|$. A point has no positive defects. For
$b>0$, $Z\setminus B$ is nonproper, so $H^{2b}(Z\setminus B)=0$.
In degree $2b-1$ the bottom weight is the image of
$H^{2b-1}(Z)$ by \cite[\S3.2]{DeligneII}; this group vanishes
by duality and $H^1(Z)=0$, as in Lemma~\ref{lem:corner-evaluation}.
In lower degrees the weight is at least the degree. Thus a positive
defect is at most $2b-2$, and at most $b$ under the extra
cohomological hypothesis. If a sector contributes to
$W_{2j-s}$, then $b\geq 1+\lceil s/2\rceil$ and, under the extra
hypothesis, also $b\geq s$.

Write $c$ for the asserted bound. Since $\mu=0$, only supports
with $|J|\le n-c$ contribute on the first page. The same dimension
bound therefore gives
\[
 \dim_\Q W_{2j-s}F_P L^j=O\bigl((P+1)^{n-c}\bigr)
\]
by strictness and convergence: for each support we count the
vectors of weight at most $P$, each with a fixed finite coefficient
space. If $c>n$ no vector contributes. The module
$N=W_{2j-s}L^j$ is stable under $R$, which has type $(0,0)$ by
Theorem~\ref{thm:weights}. It is finite over $R$ by
Theorem~\ref{thm:finite-generation}. If $N\ne0$, choose Noether
normalization variables for $R/\operatorname{Ann}_R(N)$ and lift
them to $R$. Evaluating monomials of degree at most $m$ on a
fixed list of generators of $N$ embeds their span into finitely
many copies of $N\cap F_{a m+b'}L^j$ for some fixed $a,b'$.
Consequently $\dim\operatorname{Supp}_R N\le n-c$. The ring $R$
is reduced and equidimensional of dimension $n$ by
\cite[Theorem~1.7]{LM}, first over $\C$ and then by descent.
This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torsion-weights}]
All weights of $L^j$ lie between $j$ and $2j$, and all Hodge
indices are at most $j$, by \eqref{eq:contact-mhs} with $\mu=0$.
In particular $\gr^W_{2j}L^j$ has type $(j,j)$.
By Proposition~\ref{prop:weight-support}, $W_{2j-1}L^j$ is
torsion: its annihilator avoids containment in every minimal
prime, so contains a non-zero-divisor by prime avoidance.

For $f\in R$ put
\[
 \iota_f a=\Delta(af)-(\Delta a)f=(-1)^{j-1}\{a,f\},
 \qquad a\in L^j .
\]
This sign is the one in \cite[Lemma~17.1]{LM}. Since $L^{<0}=0$,
the bracket of functions is zero and each $\iota_f$ is $R$-linear.
For rational $f\in F_q R$, Theorem~\ref{thm:weights} gives a
morphism $F_P L^j\to(F_{P+q}L^{j-1})(-1)$. Any $j$ successive
contractions land in $R(-j)$ and kill torsion.

We claim that these tests separate the elements of
$F_{\rm Hdg}^j L^j_\C$. Take a nonzero such element $a$ and its
least contact bound $P$. The symbol belongs to
$F_{\rm Hdg}^j\gr^F_P L^j_\C$ by strictness. This space injects
canonically into $F_{\rm Hdg}^j E_1^{-P,j+P}$ over $\C$:
every incoming differential comes from total degree $j-1$, with
zero $F_{\rm Hdg}^j$, so strictness identifies the top Hodge
part of each next page with a subspace of the preceding one.
By Theorem~\ref{thm:faces}, the resulting symbol consists of
sections of $K_{J(\vv)}^j$ at contact vectors $\vv$ of weight $P$,
since the next Hodge step vanishes. Choose a coefficient nonzero
on a component $Z$ of $D_{J(\vv)}$, and a corner $c\in Z$ at
which its value is nonzero by Lemma~\ref{lem:corner-evaluation}.

Let $I_c$ index the components through $c$. Lift the unit at
contact $\mathbf1_{I_c}$ on the component $c$ to $h\in R$,
and the ray units at $e_i$, $i\in I_c$, to $f_i\in R$ by
\cite[Theorems~1.5--1.6]{LM}. On the first page multiplication
by the symbol of $h$ restricts our coefficient to $c$.
On a sector already supported at $c$, contraction by the symbol
of $f_i$ adds $e_i$ and acts by $2\pi\ii\,\iota_i$:
in \eqref{eq:contact-bv} the old contact vector cancels.
Choose $j$ such indices $i_1,\ldots,i_j$ extracting a nonzero
coefficient in the logarithmic basis. Then the first-page
calculation of
\[
 \iota_{f_{i_j}}\cdots\iota_{f_{i_1}}(ha)
\]
has a nonzero coefficient at
$\vv+\mathbf1_{I_c}+\sum_\ell e_{i_\ell}$ on $c$.
No other vector has this sum, and $c$ belongs to just one component
of $D_{J(\vv)}$. This is a calculation with permanent symbols:
multiplication and rotation pass to each page, and the final
degree-zero coefficient survives unchanged by
\cite[Theorem~1.5]{LM}. Hence the displayed class is nonzero.
By $R$-linearity the same contractions do not kill $a$.

The torsion after complexification is therefore disjoint from
$F_{\rm Hdg}^j L^j_\C$. On every contact piece this Hodge
subspace surjects onto the top weight quotient by strictness.
Together with the inclusion already proved this yields both
$T^j=W_{2j-1}L^j$ and the claimed direct sum, also if torsion is
taken after extending scalars. The next weight $2j-1$ would have
a Hodge index $j$ by symmetry, so is absent. This proves
$T^1=0$ as well. The weight bounds for products and the twist
of rotation make $T^\bullet$ a BV ideal. The same operations
preserve the first summands by their Hodge degrees.

Finally, $K_J^n=\cO_{D_J}\Omega$ for every $J$. The arc class of
$\Omega$ survives since it has contact zero and Hodge index $n$.
Multiplication by this class takes the degree-zero symbols
isomorphically to all the top Hodge symbols in degree $n$ on the
first page. They survive by multiplicativity and the absence of
incoming boundaries of Hodge index $n$. Induction on the contact
bound proves the last assertion.
\end{proof}

\begin{corollary}[Top weights in a marked family]\label{cor:marked-purity}
In the family of Theorem~\ref{thm:variation}, suppose the relative
volume form has divisor $-\mathcal D$. There is one finite
\'etale cover of the base on which every
$\gr^W_{2j}(F^{\rm cont}_P\mathbb L^j)$ is constant as a rational
local system. The cover is obtained by marking the connected
components of all the closed relative boundary intersections,
including the intersection with no boundary condition.
No maximality assumption is needed for this assertion.
If the boundary is maximal, the same cover makes the filtered
graded algebra modulo torsion constant. If all the closed
intersections have connected fibres, no cover is needed.
\end{corollary}

\begin{proof}
Smoothness and properness of the closed relative intersections
give finite \'etale covers representing their fibre components.
Kill their simultaneous permutation action on a finite \'etale
cover. In a contact sector $J$, compactify the normal torus
bundle over $\mathcal D_J^\circ$ by taking the product over
$\mathcal D_J$ of the relative
$\Pj(\cO\oplus N_{\mathcal D_i/\mathcal M}|_{\mathcal D_J})$,
$i\in J$. Its boundary is the union of the zero and infinity
sections and the preimages of the remaining components of
$\mathcal D$. Intersections of these boundary divisors are
products of relative projective line bundles over closed
intersections $\mathcal D_K$. The zero and infinity sections
are globally labeled. Thus all their $H^0$ local systems are
constant on the chosen cover.

On each fibre the weight spectral sequence for this
compactification \cite[\S3.2]{DeligneII} injects
$\gr^W_{2j}H^j$ into the $H^0$ of the $j$-fold intersections
with twist $(-j)$: no term enters $E_1^{-j,2j}$.
The edge maps commute with transport. On rational cohomology
they are the iterated residues, given by evaluation on ordered
products of small positive normal circles; these circles vary
locally in relative normal crossings charts.
Because the volume form has
divisor $-\mathcal D$, the contact cohomology in
\eqref{eq:contact-mhs} has zero shift. Exactness of taking
weight-graded objects in the relative contact spectral
sequence shows that the contact-graded pieces of each
$\gr^W_{2j}(F^{\rm cont}_P\mathbb L^j)$ are constant.
The latter is a polarizable pure variation of type $(j,j)$.
After Tate twist its polarization supplies a flat definite
form, so each invariant rational subspace splits by its
orthogonal complement. Consequently the whole finite piece
is constant. The same cover works for all $P,j$, without a
bound on the contact stage. The torsion identification of
Theorem~\ref{thm:torsion-weights} and the compatibility of
fusion with the relative filtrations give the final assertion
in the maximal case. This does not apply to the lower weights
or to the extensions between the weight pieces.
\end{proof}

\section{Splitting logarithmic classes and bounding rotation}
\label{sec:hodge-applications}

We prove Theorems~\ref{thm:positive-pss} and~\ref{thm:anticanonical-bv}.
Both concern operations on the abutment. The first constructs a section
of every symbol map. The second identifies the only weight subspace
that can receive a lower-contact term of rotation in degree $n+1$.

\subsection{Positive log canonical class}
Here $H^*_{\log}(M,D)$ denotes the direct sum in
\eqref{eq:contact-mhs}, with the first-page product and rotation
and with the filtration by $w(\vv)\le P$.

\begin{theorem}[Canonical logarithmic splitting]\label{thm:positive-pss}
Suppose $X$ has a nowhere-vanishing algebraic volume form $\Omega$,
$K_M+D\sim_{\Q}cA$ for $c\in\Q_{>0}$, and
$H^j(N_J^\times;\Q)$ is pure of weight $2j$ for every $J,j$,
including $N_\varnothing^\times=X$. The contact spectral sequence
degenerates at $E_1$. There is a canonical isomorphism of filtered
graded unital BV algebras
\[
               J_D:\LH^*_{\Omega}(X;\Q)\xrightarrow{\ \sim\ }
                         H^*_{\log}(M,D)
\]
which induces the identity on logarithmic symbols.
Choose $N>0$ and $g\in\C(M)^\times$ with
$\operatorname{div}(g)=N(\operatorname{div}_M\Omega+D-cA)$.
For a loop $\alpha$ put $\gamma=N^{-1}\operatorname{ord}_t(g\circ\alpha)$.
On its summand of degree $k$ and contact weight $P$ put
$h=h(k,P,\gamma)=2k-2cP-2\gamma$, an integer whenever the summand
is nonzero. The loop logarithmic PSS map
$\operatorname{PSS}^{\rm loop}_{\log}=J_D^{-1}$
lifts that summand by inverting the symbol isomorphism
\[
 W_h F_P L^k_\gamma \xrightarrow{\ \sim\ }
           \operatorname{gr}^F_P L^k_\gamma,
 \qquad L^k=\LH^k_\Omega(X;\Q).
\]
Here $W$ denotes the Hodge-theoretic weight filtration.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:positive-pss}]
The $\Q$-linear equivalence in the hypothesis gives $N$ and $g$ as in
the statement. The divisor of $g$ is supported on $D$, so $g|_X$ is
a unit. The function $\alpha\mapsto N^{-1}\operatorname{ord}_t(g\circ\alpha)$ on loops is
locally constant and its level sets are open and closed.
On every pole stage there are finitely many such levels, since
on a contact vector $\vv$ one has
\begin{equation}\label{eq:positive-charge}
  \gamma=\sum_j (1-a_j-ck_j)v_j
         =\tfrac12\mu(\vv)-c\,w(\vv).
\end{equation}
Two choices $(N,g),(N',g')$ give the same $\gamma$. Indeed,
$g^{N'}/(g')^N$ has zero divisor on the smooth proper variety $M$
and is therefore constant on each connected component.
Rotation preserves $\gamma$. For fusion,
apply \cite[Proposition~11.9 and Remark~11.11]{LM} to $g$.
The order of the norm in the finite free marked source algebra
gives the total unit valuation on the collision family. On the
separated fiber it is the sum of the two orders, and on the
central fiber it is the order on the output. The idempotents of
these open and closed level sets descend to the finite factors.
Thus the Hodge localization diagrams of Section~\ref{sec:hodge}
split before passage to cohomology, and fusion adds the levels.

Fix total degree $k$, pole bound $P$ and a level $\gamma$.
Every summand of the corresponding $E_1$ term has
$\mu=2cP+2\gamma$. By the purity hypothesis and
\eqref{eq:contact-mhs} its only weight is
\[
  2(k-\mu)+\mu=2k-2cP-2\gamma=h.
\]
On page $r\geq1$ the differential goes to degree $k+1$, pole
bound $P-r$, and the same $\gamma$. The target is a subquotient
of a pure term of weight $h+2+2cr$. Hence $d_r=0$.
Strong convergence identifies $\gr^F_P L^k_\gamma$ with the given
logarithmic term as a Hodge structure.

In $F_{P-1}L^k_\gamma$ every contact quotient of bound $P'<P$
has weight $h+2c(P-P')>h$. As the filtration up to $P-1$ is
finite, $W_h F_{P-1}L^k_\gamma=0$. Applying the exact functor $W_h$
to the symbol sequence at $P$ gives the asserted symbol isomorphism.
These inverses split each finite filtration piece by induction on
$P$, and their direct sum gives $J_D^{-1}$. For inputs of degrees $k,l$,
bounds $P,Q$ and levels $\gamma,\gamma'$, one has
\[
 h(k,P,\gamma)+h(l,Q,\gamma')
       =h(k+l,P+Q,\gamma+\gamma').
\]
Fusion of the lifted inputs therefore lies in the unique weight
subspace lifting the product of their symbols. This proves
multiplicativity, including when the symbol vanishes. The arc-stage
unit lifts its own symbol. Similarly
$h(k-1,P,\gamma)+2=h(k,P,\gamma)$, where the $2$ is the weight
of $\Q(-1)$. Strict compatibility of rotation with weights gives
$J_D\Delta=\Delta_{\log}J_D$.

\end{proof}

\subsubsection{Example: four boundary curves on a quadric surface}\label{sec:rulings}

We apply Theorem~\ref{thm:positive-pss} to a boundary whose components
span a Picard group of rank two. Put $M=\Pj^1_x\times\Pj^1_y$,
$D_1=\{x=\infty\}$ and $D_2=\{y=\infty\}$. Choose two smooth
general curves $D_3,D_4$ of bidegree $(1,1)$ so that
$D=\sum_{i=1}^4D_i$ has simple normal crossings with no triple
point. Take $X=M\setminus D$ and $A=D$. In $\operatorname{Pic}(M)$,
\[
 [D]=(3,3),\qquad K_M+D=(1,1)=\tfrac13[A].
\]
Each punctured component $D_i^\circ$ is an open subset of $\Pj^1$
with trivial Picard group. Thus $N_{\{i\}}^\times$ is a product of
$D_i^\circ$ and $\Gm$. Over each double point the normal torus is
$\Gm^2$. These positive-contact tori have pure cohomology of
weight twice the degree.

For the arc stage the four divisor classes span $H^2(M;\Q)$.
The Gysin map from the four components has a two-dimensional kernel,
so $H^1(X;\Q)=\Q(-1)^2$. The weight-two quotient of $H^2(M)$
in $H^2(X)$ vanishes and the components have $H^1(D_i)=0$.
In weight four the Gysin differential from the double points is
the oriented incidence map of the boundary graph. The graph has
seven edges (the last two curves meet twice), four vertices and one
connected component, so its cycle space has dimension four. The
weight spectral sequence of \cite[3.2.4]{DeligneII} gives
\[
        H^0(X)=\Q,\qquad H^1(X)=\Q(-1)^2,\qquad
        H^2(X)=\Q(-2)^4;
\]
higher groups vanish by affineness. This verifies purity on every stratum.

Choose $\Omega=dx\wedge dy$. Then
$\operatorname{div}_M\Omega=-2D_1-2D_2$. If $F_3,F_4$ are the
affine equations of the last two curves on $\A^2_{x,y}$, one can
take $N=3$ and $g=(F_3F_4)^2$ in Theorem~\ref{thm:positive-pss}.
Indeed $\operatorname{div}(F_i)=D_i-D_1-D_2$. Consequently
\[
 3\gamma=-4(v_1+v_2)+2(v_3+v_4),
 \qquad \mu(\vv)=-2(v_1+v_2)+2(v_3+v_4).
\]
Write $e_i$ for the $i$th standard vector. Take the constant class
at contact $e_1$ and the constant class on the torus over one chosen
point of $D_3\cap D_4$ at contact $e_3+e_4$. Their logarithmic
product is zero since $D_1\cap D_3\cap D_4$ is empty.
Denote their canonical lifts by $u,v$. They have degrees $-2,4$ and
weights $-2,4$, respectively. The sum of their unit orders is zero.
Their total meridian class also vanishes. Indeed $(1,0,1,1)$ is
the intersection vector of the curve $\Pj^1_x\times\{y_0\}$, so
the homology sequence of $(M,X)$ makes the sum of meridians zero
in $H_1(X;\Z)$. This is the $H_1(X;\Z)$-grading on the Floer
spectral sequence discussed after \cite[Theorem~4.31]{GP}.
For the natural complex structure, the horizontal ruling through
our chosen point meets $D$ in exactly two points, the other one
on $D_1$. Generality ensures transversality to each component it
meets. Thus this compactification has a
two-pointed relative sphere for that complex structure.

The zero symbol places $uv$ below contact weight three. At
$\gamma=0$ one has $v_3+v_4=2(v_1+v_2)$, hence the only possible
smaller weight is zero. The possible arc contribution belongs to
$H^2(X)=\Q(-2)^4$. Its weight is four, whereas the product has
weight two. It follows that $uv=0$. More generally, $J_D$
computes every product and every rotation on this complement from
the logarithmic formulas in Section~\ref{sec:faces}.

\subsection{A smooth ample anticanonical boundary}
\begin{theorem}[Rotation for a smooth ample anticanonical divisor]
\label{thm:anticanonical-bv}
Let $M$ be a smooth connected projective $n$-fold, $n\geq2$, and $D$
a smooth ample anticanonical divisor. Choose $\Omega$ with
$\operatorname{div}_M\Omega=-D$. The contact spectral sequence of
$X=M\setminus D$ degenerates at $E_1$. On the full loop cohomology,
\begin{gather*}
 \Delta|_{L^k}=0 \quad(k\notin\{n,n+1\}),\\
 \Delta(L^{n+1})\subseteq
 \bigl(\operatorname{im}(H^n(M;\Q)\to H^n(X;\Q)
                             \xrightarrow{\iota_X}L^n)\bigr)(-1).
\end{gather*}
In particular the possible contribution from degree $n+1$ has
contact zero. In degree $n$ the operator on the positive-contact
symbols is $m\,p^*p_!$ at contact order $m$, for the oriented
normal circle bundle $p:S\to D$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:anticanonical-bv}]
Write $i:D\hookrightarrow M$, $e=c_1(N_{D/M})$, and
$N^\times=N_{D/M}\setminus D$. All shifts $\mu$ vanish. At every
positive contact the ordinary Gysin sequence gives an exact sequence
of mixed Hodge structures
\[
 0\to\operatorname{coker}\bigl(e:H^{k-2}(D)(-1)\to H^k(D)\bigr)
 \to H^k(N^\times)
 \to\ker\bigl(e:H^{k-1}(D)(-1)\to H^{k+1}(D)\bigr)\to0 .
\]
The end terms have weights $k$ and $k+1$. Hard Lefschetz on the
$(n-1)$-fold $D$ makes the kernel zero for $k<n$ and the cokernel
zero for $k\geq n$.

At contact zero apply the Gysin sequence to $(M,D)$. For $k<n$ the
map $i_*:H^{k-1}(D)(-1)\to H^{k+1}(M)$ is injective. Indeed, weak
Lefschetz identifies $H^{k-1}(D)$ with $H^{k-1}(M)$, and $i_*i^*$
is cup product with the ample class $[D]$, injective in this range.
It follows that $H^k(X)$ is pure of weight $k$ for $k<n$. For $k=n$
the possible weights are $n,n+1$, and
\[
       W_n H^n(X)=\operatorname{im}(H^n(M)\to H^n(X)).
\]
Affineness and smoothness give $H^k(X)=0$ for $k>n$.
Thus consecutive total degrees on the first page have disjoint
weights. Theorem~\ref{thm:weights} gives degeneration, and in
particular identifies the arc stage with $F_0L^*$. Exactness of the
weight filtration on each finite contact piece now gives
\[
 \begin{array}{c|ccc}
 k & k<n & k=n & k>n\\ \hline
 \text{weights of } L^k & k & n,\ n+1 & k+1 .
 \end{array}
\]
In the middle column all positive-contact quotients are pure of
weight $n+1$. Consequently $W_n L^n=W_n F_0 L^n$ equals the
stated ambient image.

For $k<n$ the target $L^{k-1}(-1)$ has weight $k+1$, and for
$k>n+1$ it has weight $k+2$. In either range it has no weight in
common with $L^k$. For $k=n+1$ the source has weight $n+2$, so
the image lies in $W_{n+2}(L^n(-1))=(W_n L^n)(-1)$.
The computation of the degree-$n$ symbol is
Corollary~\ref{cor:ample}.
\end{proof}

\paragraph{Comparison with symplectic cohomology.}
Under the hypotheses of Theorem~\ref{thm:positive-pss}, composing
$J_D^{-1}$ with the companion comparison \cite[Theorem~1.1]{LF}
gives a filtered logarithmic BV isomorphism to $SH^*(X;\Q)$.
Ganatra and Pomerleano prove multiplicativity of their logarithmic
PSS map under an exclusion of relative spheres with zero, one, or
two marks for a suitable almost complex structure
\cite[Theorems~1.1 and~1.5]{GP}. Equality with that particular
map is not a consequence of the Hodge-theoretic characterization.

Theorem~\ref{thm:anticanonical-bv} concerns undeformed ordinary
rotation, including its lower-contact image. The companion
comparison transports the bound because it identifies the
contact-zero stage by the first-page comparison. For comparison,
\cite[Corollary~1.2]{GP} gives degeneration for a single smooth
divisor with $\cO_M(D)\simeq\cO_M(mH)$, $m>1$; their
Theorem~1.9 and Lemma~5.38 concern the degree-zero algebra and
its filtration in the specified anticanonical settings.
The deformed symplectic cohomology of
\cite[Theorem~1.2.1]{PS} counts cylinders that may intersect
the divisor and is a different object.

\subsubsection{Example: vanishing of a degree-seven BV operation on a fivefold}\label{sec:fivefold}

We exhibit nonzero source and target at every positive contact order
for an operation excluded by Theorem~\ref{thm:anticanonical-bv}.
Let $V\subset\Pj^4$ be a smooth cubic threefold and let
$M=V\times\Pj^2$. By adjunction $-K_M=\cO_M(2,3)$, where the
first factor is measured in the hyperplane class of $V$. A general
$D\in|\cO_M(2,3)|$ is smooth and ample. Choose $A=D$ and a
logarithmic volume form on $X=M\setminus D$ with divisor $-D$.

Put $e=c_1(N_{D/M})$. For $j=6,7$ the Gysin sequence in the
proof of Theorem~\ref{thm:anticanonical-bv} identifies
$H^j(N_{D/M}^\times)$ with
$\ker(e:H^{j-1}(D)(-1)\to H^{j+1}(D))$. By Poincar\'e duality
on the fourfold $D$, its dimension is
$\dim\operatorname{coker}(e:H^{7-j}(D)\to H^{9-j}(D))$.
Weak Lefschetz gives $H^r(D)=H^r(M)$ for $r\leq3$, and
K\"unneth gives
\[
 b_1(M)=0,\qquad b_2(M)=2,\qquad b_3(M)=10.
\]
For the last equality, the tangent sequence of the cubic gives
$c(TV)=(1+H)^5/(1+3H)$, so $\int_Vc_3(TV)=-6$. The other
Betti numbers of $V$ follow from weak Lefschetz and duality, giving
$b_3(V)=10$. Since $e\ne0$ it follows for every $m\geq1$ that
\[
 \dim \gr^F_m L^7=b_2(D)-1=1,\qquad
 \dim \gr^F_m L^6=b_3(D)-b_1(D)=10.
\]
The first-page operator between these spaces is zero by
Corollary~\ref{cor:ample}. On the abutment $L^7$ has weight eight,
while $L^6(-1)$ has weight nine. Thus the full map
$\Delta:L^7\to L^6(-1)$ vanishes, including every possible
contribution at smaller contact order. By the fixed-fibre comparison \cite[Theorem~1.1]{LF},
the same vanishing holds for the ordinary BV operator on
$SH^7(X;\Q)$.

\section{Examples}\label{sec:examples}

\subsection{The complement of a smooth plane cubic}\label{sec:cubic}

\begin{theorem}[The full BV algebra of a smooth cubic complement]\label{thm:cubic}
Let $E\subset\Pj^2$ be a smooth plane cubic and $X=\Pj^2\setminus E$. Use $A=E$ and a volume form with divisor $-E$. Put $V=H^1(E;\Q)$ with its intersection pairing $\langle u,v\rangle=\int_Eu\smile v$. Choose $z\in F_1\LH^0_\Omega(X;\Q)$ lifting the constant $1$ at contact one. As a filtered graded $\Q[z]$-module, $\LH^*_\Omega(X;\Q)$ is free on the following coefficient spaces.
\[
\begin{array}{c|cccc}
   &1&a(V)&b(V(-1))&\Q c\simeq\Q(-2)\\ \hline
 \text{degree}&0&1&2&3\\
 \text{initial contact order}&0&1&0&1 .
\end{array}
\]
Multiplication by $z$ raises the indicated filtration index by one. With the orientations specified in Section~\ref{sec:cubic}, the only nonzero pairing between positive-degree generator spaces, up to graded commutativity, is
\[
                    a(u)b(v)=\langle u,v\rangle c .
\]
On $g\in\Q[z]$ the rotation formula is
\[
              \Delta\bigl(g(z)b(v)\bigr)=g'(z)a(v).
\]
Rotation vanishes on the remaining free summands. In these formulas we use the positive unit-period generator to read the Tate lines on rational vector spaces. Extension to $\C$ gives the filtered de Rham BV algebra.
\end{theorem}

For the proof, write $E\subset\mathbf P^2$ for the
cubic, $X=\mathbf P^2\setminus E$, $V=H^1(E;\Q)$, and
$\langle u,v\rangle=\int_Eu\smile v$ for the intersection form.
Use the polarization $A=E$. Since $K_{\mathbf P^2}+E=0$, a
logarithmic volume form exists and every contact shift is zero.
There is one stratum of each contact order $m\geq1$, with
punctured normal bundle $\pi:N^\times\to E$.

The cubic has normal bundle of degree $9$. In the Gysin sequence of
$N^\times$, the Euler map $H^0(E)(-1)\to H^2(E)$ is consequently
an isomorphism. For the complement $X$, the maps
$H^0(E)(-1)\to H^2(\mathbf P^2)$ and
$H^2(E)(-1)\to H^4(\mathbf P^2)$ are isomorphisms as well.
The two sequences give the following table of rational mixed Hodge
structures. All higher groups vanish.
\[
\begin{array}{c|cccc}
           &H^0&H^1&H^2&H^3\\ \hline
 X         &\Q&0&V(-1)&0\\
 N^\times &\Q&V&V(-1)&\Q(-2)
\end{array}
\]
Here the degree-two identifications are the residue for $X$ and
integration over the normal circle for $N^\times$. We use
fiber-first integration, so that an angular form of period one
wedge a pullback integrates to that pullback coefficient. The face map
$H^2(X)\to H^2(N^\times)$ is an isomorphism under these
identifications. Indeed, the boundary map for
$(\mathbf P^2,X)$, followed by the inverse Thom isomorphism, is
restriction to the normal circle bundle followed by integration
along its oriented fibers. This follows by excision to the normal
disk bundle and naturality of the boundary of its disk--sphere pair.

Theorem~\ref{thm:anticanonical-bv} gives $E_1=E_\infty$. The table
then gives pure weights $0,1,3,4$ in degrees $0,1,2,3$ on each finite
contact filtration piece. The tensor square in degree one has weight $2$ and the target in degree two has weight $3$. Since fusion respects weights, it follows that
\[
                      \LH^1_\Omega(X)\,\LH^1_\Omega(X)=0.
\]
This eliminates possible lower-contact corrections to the vanishing
product on the first page.

Choose $z\in F_1\LH^0_\Omega(X)$ lifting $1\in H^0(N^\times)$.
The contact-one generators $a(u)$ of degree one and $c$ of degree
three have unique lifts from the first page since the corresponding
contact-zero groups vanish. Normalize $a(u)$ by $\pi^*u$ and $c$
by the negative of the positive generator of $H^2(E)(-1)$ under
fiber-first integration over the normal circle. Write $b(v)$ for the arc-stage class of degree
two with residue $v$ (with its Tate twist understood).
Multiplication by the symbol of $z$ on every positive-contact
summand is the identity between successive copies of
$H^*(N^\times)$ by the first-page product of \cite[Lemma~11.7]{LM}.
From contact zero this multiplication is an isomorphism in degrees
zero and two by the face calculation above. Hence the
$\Q[z]$-linear map from the free module on
\[
  1,\qquad a(V),\qquad b(V(-1)),\qquad c\,\Q(-2)
\]
to $\LH^*_\Omega(X;\Q)$ is an isomorphism. Indeed, endow the
generators with contact orders $0,1,0,1$, respectively. The
map is an isomorphism on successive quotients, hence on each finite
filtration piece by induction, and the filtration is exhaustive.

Finally $a(u)b(v)$ lies in $F_1\LH^3_\Omega(X)$ and has symbol
$\pi^*u\smile b(v)|_{N^\times}$. Its image under circle integration
is $-u\smile v$ since the degree-one pullback crosses the angular
factor in fiber-first integration. As $F_0\LH^3_\Omega(X)=0$,
the full product is $\langle u,v\rangle c$. Together with
$a(u)a(v)=0$, graded commutativity and the vanishing in degrees
above three, this determines the multiplication. Theorem~\ref{thm:anticanonical-bv} leaves only the operator from
degree two, since $H^2(\Pj^2)\to H^2(X)$ is zero. The arc-stage rotation gives $\Delta b(v)=0$.
By Corollary~\ref{cor:ample} with $D=E$ and $m=1$, rotation on the contact-one symbol of $zb(v)$ is pullback after integration over the normal circle. The integral of this symbol is $v$, whose pullback is the symbol of $a(v)$. Thus $\Delta(zb(v))=a(v)$,
since $F_0\LH^1_\Omega(X)=0$.

For $f\in\Q[z]$ put $D_v(f)=\Delta(fb(v))-f\Delta b(v)$. The BV seven-term identity on $f,g,b(v)$ gives $D_v(fg)=fD_v(g)+gD_v(f)$, since $\Delta$ vanishes on $\Q[z]$ by degree. As $D_v(z)=a(v)$, we obtain
\[
                   \Delta(f(z)b(v))=f'(z)a(v).
\]
The operator vanishes on the other three free summands.
Complexification gives the asserted de Rham BV algebra.

For an explicit de Rham coefficient take $E:y^2=4x^3-g_2x-g_3$ with nonzero discriminant. In $H^1_{\dR}(E)$ take $\omega=dx/y$ and the differential of the second kind $\nu=x\,dx/y$. With algebraic trace on $H^2_{\dR}(E)$ the coefficient of $\omega\smile\nu$ is $1$ \cite[(2.13)]{Movasati}. Indeed at the point at infinity the parameter $t=-2x/y$ gives $x=t^{-2}+O(t^2)$ and $\omega=(1+O(t^4))dt$, so $\operatorname{Res}_{t=0}((\int_0^t\omega)\nu)=1$. Thus in this basis the positive-degree pairing is computed by the alternating matrix with upper right entry $1$ when its target line is trivialized by algebraic trace. With ordinary period comparison the integral over $E$ is $2\pi\mathrm i$ times the algebraic trace, which accounts for the normalization of $c$ in the rational presentation.

\begin{remark}[The first three theta classes]\label{rem:first-three-theta-classes}
Write $\vartheta_m=\vartheta_{m,E}$ for the normalized fundamental
class of the reduced closure of the contact-$m$ stratum, and put
$\vartheta_0=1$. The lift $z$ in Theorem~\ref{thm:cubic} is determined
up to addition of an element of $F_0\LH^0_\Omega(X;\Q)=\Q\,1$.
For $z=\vartheta_1$ one has
\[
             \vartheta_2=z^2,\qquad \vartheta_3=z^3-6\cdot 1 .
\]
Thus the triangular relation of \cite[Remark~15.6]{LM} first has a
nonzero lower-contact term at $m=3$. In the scattering product
$\vartheta_1\vartheta_2$ for the cubic, the coefficient of
$\vartheta_0$ is the polynomial $(N_{1,2}+2N_{2,1})t^3=6t^3$,
since $N_{1,2}=4$ and $N_{2,1}=1$ \cite[Example~5.4]{Grafnitz}.
Evaluating this structure constant at $t=1$ gives the same $6$.
\end{remark}

\begin{proof}
We count the branches of the collision at the generic point of each
output component. We adapt the method of \cite[\S\S19.5--19.6]{LM}
to the smooth cubic and the marks $s,-s$. The tangent lines through
a general point will parametrize the branches over the arc component.

\smallskip\noindent\emph{The input cycle.}
Let $H$ be a homogeneous cubic defining $E$. Use the affine
generators $M/H$ of $X$ for all monomials $M$ of degree three.
For $(p,q)=(1,1)$ or $(2,1)$ take the collision family
$S=\mathcal Z_{p,q}$ with contacts $p$ at $t=s$ and $q$ at $t=-s$.
The pole conditions
of \cite[Definition~6.4 and Example~6.8]{LM} make
\[
 N_M=(t-s)^p(t+s)^q(M/H)(\gamma)
\]
regular on the completed marked source of the universal loop $\gamma$.
In particular $f_M=N_M|_{t=s}$ is a regular function on $S$.
Indeed, reduction modulo $q_0=t^2-s^2$ gives a polynomial of degree
at most one in $t$, and evaluation at $s$ uses only its two coefficients.

Choose a nice affine \'etale chart $h:U=Y\times\A^J\to S$ meeting
the output stratum in question. Retain on the finite factor $Y$ the
pole inclusions, the exact contact loci and the functions $f_M$.
On the output arc locus also retain the center map to $X$, by lifting
its finitely many affine coordinates from this closed locus to $U$.
These choices are possible by \cite[Lemma~3.15(iii), Theorem~7.1
and Proposition~7.9]{LM}. Work on one level $\delta$ of the relative
volume index. Let $W\subset Y$ be the reduced closure of the exact
separated input of contacts $(p,q)$, and $Z\subset Y_0$ the reduced
closure of a connected piece of output contact $r$.

By \cite[Lemma~15.3 and Proposition~15.4]{LM}, $Z$ is an irreducible
component of dimension $\delta$. Over $s\ne0$ the exact input is
smooth of relative dimension $\delta$ by separated factorization
and additivity of the indices. Its reduced closure there represents
the exterior product of the two theta classes with $[\Gm]$, with
coefficient one on each component. Indeed, smooth comparisons
preserve the fundamental classes and commute with taking reduced
closures, as does adjoining the affine factor $\A^J$. Each component
of $W$ therefore dominates the parameter and has dimension $\delta+1$.

Write $\eta_Z$ for the generic point of $Z$ and $\kappa=\C(Z)$.
The coefficient along $Z$ vanishes if $\eta_Z\notin W$. Otherwise
$\cO_{W,\eta_Z}$ is reduced of dimension one and $s$ is a
non-zero-divisor. For the finite normalization $\nu:W^\nu\to W$
the coefficient is
\[
 \sum_{y\in\nu^{-1}(\eta_Z)}
       [\kappa(y):\kappa]\,\operatorname{ord}_y(s).
\]
Indeed, $\nu_*[W^\nu]=[W]$. Apply the chartwise cap and boundary
of Section~\ref{subsec:inward-ray} to the punctured cycle. The
projection formula for the angular class and naturality of the
localization boundary under proper pushforward give
\[
 \partial_{\BM}\bigl(\theta_s\frown[W^\times]\bigr)
  =\nu_{0,*}\partial_{\BM}
     \bigl(\nu^*\theta_s\frown[(W^\nu)^\times]\bigr),
\]
where $\nu_0$ is the map on central fibers. At the generic point
$y$ of a divisor over $Z$, write $s=u\pi^e$ with $u$ a unit and
$\pi$ a uniformizer. Since $ds/s=du/u+e\,d\pi/\pi$, the integral
of $\nu^*\theta_s$ on a positive transverse circle is $e$.
The boundary contributes $+e$ and $\nu_{0,*}$ multiplies this by
the residue-field degree. Equivalently, for $K=\bar\kappa$ we sum
the orders over geometric branches $(y,\iota)$, one for each
$\kappa$-embedding
$\iota:\kappa(y)\hookrightarrow K$.

\smallskip\noindent\emph{Possible outputs.}
Fix $\xi=(\bar\eta_Z,0)\in U(K)$ over the geometric generic point
of $Z$. Completing the valuation ring of a branch and extending
its coefficient field via $\iota$ gives a map $\operatorname{Spec}
K[[\tau]]\to W^\nu$ with $s=\tau^e$, after extracting an $e$-th
root of the unit. Project to $Y$ and set all coordinates in $\A^J$
to zero, so that every branch specializes to $\xi$ in the chart.
For $R=K[[\tau]]$ or $K[\lambda][[\tau]]$ and $s=\tau^e$ the
completed marked source has coordinate ring
\[
 R[[q_0]][t]/(t^2-s^2-q_0)\ \xrightarrow{\ \sim\ }\ R[[t]],
 \qquad q_0\longmapsto t^2-s^2 .
\]
Substitution converges in the $(\tau,t)$-adic topology. Modulo
$\tau$ the map is the even-odd decomposition, and the isomorphism
lifts successively since both rings are $\tau$-adically complete,
separated and $\tau$-torsion free.

The resulting map from the complement of $t=\pm s$ in
$\operatorname{Spec}K[[\tau,t]]$ to $X$ is a wedge. Represent it by
a homogeneous triple $B$ over $K[[\tau,t]]$, clearing denominators
and cancelling common prime factors. At every height-one prime
some coordinate is a unit. Away from the marks the wedge lands
in $X$. The generic point of the branch maps to the generic point
of a component of $W$, hence to the exact input locus. Thus at
the primes $t-s,t+s$ the orders of $H(B)$ are $p,q$, respectively.
Unique factorization gives
\[
 H(B)=u(t-s)^p(t+s)^q,\qquad u\in K[[\tau,t]]^\times .
\]
Write $B(0,t)=t^j b(t)$ with $b(0)\ne0$. Taking $t$-orders gives
$p+q=3j+r$ since $r=\operatorname{ord}_t H(b(t))$.
The coefficient at contact $p+q$ is one by the first-page product.
Hence $\vartheta_1^2=\vartheta_2$ and
$\vartheta_2\vartheta_1-\vartheta_3$ is a multiple of $\vartheta_0$.

\smallskip\noindent\emph{The six tangent lines.}
Take $(p,q)=(2,1)$ and $Z$ an arc component. Write $\alpha=[b(t)]$
for the arc represented by $h(\xi)$. Its center $x=[b(0)]$ is general
in $X$. Indeed, $Z\times\A^J$ is open in the reduced pullback of
the arc locus, so its image contains a nonempty open subset of the
irreducible arc space of $X$. Evaluation at the center is dominant
and factors on this chart through $Z$. In particular $x$ avoids
the finitely many flex tangents.

For any branch we now have $j=1$. Multiply its triple by a unit
so that $B(0,t)=t b(t)$ for our fixed representative $b$. Write
\[
 B=tA(\tau,t)+\tau^d C(\tau),\qquad C_0=C(0)\ne0,\qquad
 A_0=A(0,0)=b(0).
\]
Here $d$ is the common order extracted from $B(\tau,0)$, which is
nonzero since $H(B(\tau,0))=u(\tau,0)s^3$. Put
$u_0=u(0,0)=H(A_0)\ne0$. If $d<e$, set $t=\tau^d w$, divide by
$\tau^{3d}$ and reduce modulo $\tau$. The identity
$H(C_0+wA_0)=u_0w^3$ gives a flex tangent through $x$, since
$H(C_0)=0$ and $H(A_0)\ne0$. If $d>e$, the substitution
$t=\tau^e w$ gives the impossible identity
$u_0 w^3=u_0(w-1)^2(w+1)$. Thus $d=e$ and
\[
                  H(C_0+wA_0)=u_0(w-1)^2(w+1).
\]
The two distinct roots imply that $A_0,C_0$ are independent.
The line $w\mapsto[C_0+wA_0]$ has double contact at $1$, simple
contact at $-1$ and value $x$ at $\infty$.

Projection from $x$ gives a degree-three map $E\to\Pj^1$ with
ramification divisor of degree six by Riemann--Hurwitz. All
ramification is simple and a line cannot have two double contacts
with a smooth cubic. Each of the six tangents has a unique
parametrization with the three specified values. Fixing $A_0$
fixes the common scalar, so there are exactly six choices of $C_0$.

\smallskip\noindent\emph{Lifting a line.}
Fix such a $C_0$. Given $A$ reducing to $b(t)$, seek $B=tA+sC$
with $C$ independent of $t$ and reducing to $C_0$. Evaluating
$H(B)$ and its first $t$-derivative at $s$, and $H(B)$ at $-s$,
then cancelling the powers of $s$, gives the equations
\[
 \begin{aligned}
 H(C+A(s))&=0,\\
 dH_{C+A(s)}\bigl(A(s)+s(\partial_t A)(s)\bigr)&=0,\\
 H(C-A(-s))&=0 .
 \end{aligned}
\]
Here $A(\pm s)$ denotes evaluation in $t$. Put $Q_\pm=C_0\pm A_0$.
The rows of the Jacobian in $C$ at the special point are
\[
 dH_{Q_+},\qquad \operatorname{Hess}_{Q_+}(H)(A_0,-),\qquad
 dH_{Q_-}.
\]
Their values on the ordered pair $Q_+,A_0$ are respectively
$(0,0),(0,4u_0),(8u_0,4u_0)$ by homogeneity and the cubic identity
in $w$. The first row is nonzero by smoothness of $E$. Thus the
Jacobian is invertible.

For $A=b(t)$ this gives a unique solution $C$ lifting $C_0$ over
$K[[s]]$. For any branch with this line, set
$A_\lambda=b+\lambda(A-b)$ and solve over $K[\lambda][[\tau]]$
with $s=\tau^e$. At each order the same invertible constant matrix
determines the next coefficient of $C$. By uniqueness the endpoints
at $\lambda=1,0$ recover the given wedge and the base change of
the solution for $A=b$, respectively.

In both constructions the first two equations imply divisibility
of $H(B)$ by $(t-s)^2$. Evaluating the quotient at $-s$ and
cancelling $4s^2$ shows that $t+s$ divides the quotient. The
remaining factor reduces to $H(b(t))$, a unit. The triples
$B(\pm s)/s$ reduce to $Q_\pm\ne0$, so the contacts are exact
after inverting $s$. The ratios $M(B)/H(B)$ satisfy the marked
pole bounds and specialize to $(M/H)(\alpha)$. By the completed
source isomorphism these are families in $S$ with fixed special
loop $h(\xi)$.

\smallskip\noindent\emph{Branches and multiplicities.}
Apply the following argument first to each solution over $K[[s]]$
and then to the interpolation over $K[\lambda][[\tau]]$. Denote
the parameter ring by $R$, taking $\tau=s$ in the first case.
Formal \'etaleness of $h$ lifts the family uniquely through $\xi$
on every thickening modulo $\tau^n$. Affineness and completeness
give the lift over $R$. Its projection to $Y$ lies in $W$ after
inverting $s$, hence everywhere since $R$ has no $s$-torsion.
In particular the six solutions over $K[[s]]$ show that
$\eta_Z\in W$.

Every function nonzero at $\eta_Z$ pulls back to a unit in $R$,
since its reduction is a nonzero constant. The kernel of
$\cO_{W,\eta_Z}\to R$ is a prime avoiding $s$, hence a minimal
prime of this one-dimensional local ring. The induced embedding
of the component's fraction field into $\operatorname{Frac}(R)$
maps the integral closure of the component's local ring into $R$
by normality of $R$. This
gives a unique lift to $W^\nu$. For the interpolation the special
$\lambda$-line maps to a single geometric branch, since it is
reduced and connected and the geometric normalization fiber is
finite. By uniqueness, restriction to either endpoint and the
substitution $s=\tau^e$ preserve the lifted branch. Thus every
branch comes from the solution over $K[[s]]$ for its line. Its
order $\operatorname{ord}_y(s)$ divides the order of $s$ in
$K[[s]]$, so it equals one.

Finally the residues of the quotients $f_M/s^3$ separate the six
geometric branches.
On a lifted wedge,
\[
     \frac{f_M}{s^3}=\frac{M(C+A(s))}{u(\tau,s)}
          \equiv \frac{M(Q_+)}{H(A_0)}\pmod{\tau}.
\]
The normalized branch valuation thus makes $f_M/s^3$ regular at
$y$, with the displayed residue under $\iota$. These residues
recover $[Q_+]$ by the cubic Veronese embedding. Distinct tangents
give distinct points of tangency and hence distinct geometric
branches. Summing their orders gives
$\vartheta_2\vartheta_1=\vartheta_3+6\cdot 1$, as claimed.
\end{proof}

\smallskip\noindent\emph{Variation of the cubic complement.}
Let $f:\mathcal E\to T$ be a smooth family of plane cubics in $\Pj^2\times T$ over a smooth base. Work over an open set equipped with a relative logarithmic volume form on the complement, and use $\mathcal E$ as the pole divisor. For the variation of Theorem~\ref{thm:variation} there are canonical isomorphisms
\[
       F^{\rm cont}_1\mathbb L^1\simeq R^1f_*\Q,\qquad
       F^{\rm cont}_0\mathbb L^2\simeq (R^1f_*\Q)(-1).
\]
Indeed, $F^{\rm cont}_0\mathbb L_t^1=0$ and the contact spectral sequence degenerates at
$E_1$ on every fiber. Thus the contact-one symbol identifies
$F^{\rm cont}_1\mathbb L_t^1$ with $H^1(N_{E_t/\Pj^2}^{\times};\Q)$, and pullback
identifies the latter with $H^1(E_t;\Q)$ by the normal Gysin sequence.
In degree two the surviving arc-stage term equals $F^{\rm cont}_0\mathbb L_t^2$, and residue along $E_t$ identifies it with $H^1(E_t;\Q)(-1)$. The symbol,
pullback and residue are morphisms over $T$, and the fiberwise
isomorphisms therefore give the displayed identifications. Under the
trace identification $F^{\rm cont}_1\mathbb L^3\simeq\Q_T(-2)$ with the orientation
chosen above, fusion on $F^{\rm cont}_1\mathbb L^1\otimes F^{\rm cont}_0\mathbb L^2$
is the flat intersection pairing with the indicated Tate twist.

For example, take $T=\A^1\setminus\{0,1\}$ and the Legendre cubic
$G_t=Y^2Z-X(X-Z)(X-tZ)=0$. The form
\[
 \frac{X\,dY\wedge dZ-Y\,dX\wedge dZ+Z\,dX\wedge dY}{G_t}
\]
descends to a relative logarithmic volume form on the entire family
of complements. Write $x=X/Z$, $y=Y/Z$,
$\omega=dx/y$ and $\nu=x\,dx/y$. In the flat bundle $(F^{\rm cont}_1\mathbb L^1)\otimes_{\Q_T}\mathcal O_T$, the Hodge line $F^1_{\rm Hdg}$ is generated by $[\omega]$.
The differential $\nu$ has a double pole with zero residue at infinity.
A rational primitive of $\nu-a\omega$ would have a single simple pole on $E_t$,
which is impossible on a curve of genus one. By the description of $H^1_{\dR}(E_t)$ by differentials of the second kind modulo exact differentials, $[\omega],[\nu]$
are a de Rham basis. Compute the Gauss--Manin connection first
off the four branch sections, where the covering is \'etale.
Differentiating at fixed $x$ gives
$\partial_t\omega=\omega/(2(x-t))$. Restriction from $H^1$ of the
compact fiber to the punctured fiber is injective by the residue
sequence. Thus the following identity of differentials gives the
connection on the compact curve.
\[
 2\,d\!\left(\frac{y}{x-t}\right)
  =\left(x-t+\frac{t(1-t)}{x-t}\right)\omega,
 \qquad
 \nabla_{\partial_t}[\omega]
  =\frac{[\nu]-t[\omega]}{2t(t-1)} .
\]
The image modulo the Hodge line is nonzero for every $t\in T$.
Thus in a local flat marking the period map of
$F^{\rm cont}_1\mathbb L^1$ has nonzero differential everywhere,
while parallel transport preserves the pairing
$F^{\rm cont}_1\mathbb L^1\otimes F^{\rm cont}_0\mathbb L^2
\to\Q_T(-2)$.

\subsection{The exchange product on the hyperbola complement}\label{sec:hyperbola}
Let $X=\{(x,y)\in\A^2:xy\ne1\}$, put $f=xy-1$, and use
$dx\wedge dy/f$ for the volume grading. Compactify in $\Pj^2$ with
$x=Z_1/Z_0$, $y=Z_2/Z_0$ and use the reduced boundary
$L+Q$ as polarization, where $L=(Z_0=0)$ and
$Q=(Z_1Z_2=Z_0^2)$. For contact $(\ell,q)$ along $(L,Q)$ the
contact weight is $\ell+q$, and $\operatorname{div}(f)=Q-2L$
gives $\operatorname{ord}_t f=q-2\ell$.
Index the theta classes $\theta_{k,n}$ by the generic orders
$(k,n)=(\operatorname{ord}_t f,\operatorname{ord}_t x)$ as in
\cite[\S\S25.1--25.2, equation~(233)]{LM}.
Write $U=\theta_{1,0}$, $V=\theta_{-1,0}$ and $W=\theta_{0,1}$.
Their generic contacts are $(0,1)$, $(1,1)$ and $(1,2)$,
respectively, so their
contact weights are $1,2,3$.

We use the collision closure and its endpoint identifications in the setting of
\cite[Example~6.8 and Lemma~25.3]{LM}. At marks $s,-s$ write
$x=a(z)$, $y=b(z)/(z+s)$ and put $A=a(s)$, $B=b(s)$.
On the separated family $f$ has a zero at $z=s$, which gives $AB=2s$ after substituting $xy=1+f$.
After retaining the coefficients determining the input sectors, the
total space of their reduced closure is an open subset of this smooth
hypersurface times an affine space. Its central components are
$C_A=(A=0)$ and $C_B=(B=0)$.

The two inputs are normalized fundamental classes. Their product
therefore reads off the codimension-one residues
\[
 \frac{ds}{s}=\frac{dA}{A}+\frac{dB}{B},
 \qquad
 \operatorname{Res}_{C_A}\frac{ds}{s}
  =\operatorname{Res}_{C_B}\frac{ds}{s}=1.
\]
The output has $(x,y)=(a,b/z)$. The generic orders of
$(x,y,f)$ are $(1,-1,0)$ on $C_A$ and $(0,0,0)$ on $C_B$.
The inverse on the corresponding images is $(a,b)=(x,zy)$,
so each output map has generic degree one. Thus $C_A$ contributes
$W$, $C_B$ contributes $1$, and $U V=1+W$. The unit is the
correction of contact weight zero. In this calculation
the description of the entire collision closure is the geometric
input furnishing the two divisors on which to take residues.

There is also a mixed degree-one product which can be calculated on
the same two divisors. Let $a_+$ and $a_-$ be the sector classes
represented by the unnormalized logarithmic differential of the
constant coefficient of $x$ at the two inputs $U$ and $V$,
respectively. Let $\eta$ be the image of the arc class $[df/f]$.
Then
\begin{equation}\label{eq:mixed-exchange}
                   U a_- - a_+ V=W\eta .
\end{equation}
Retain $a,b$ modulo $(z^2-s^2)^2$, which determines their values
and first derivatives at both marks. Write $a(z)=a_0+a_1z$ and
$b(z)=b_0+b_1z$ modulo $z^2-s^2$. On the punctured family the ratio of the two constant
coefficients is
\[
       \frac{a(-s)}{a(s)}
       =\frac{A-2s a_1}{A}=1-Ba_1=:h.
\]
This function extends to a unit on the entire collision closure.
Indeed, the coefficient model for the presentation in \cite[equation~(228)]{LM}
inverts both
\[
  H=1-Ab_1-Ba_1+2sa_1b_1=(1-Ab_1)h,\qquad J=(ab)'(s)-1 ,
\]
where the prime is differentiation in $z$ before truncation.
The difference of the input forms is therefore the restriction of
$dh/h$. By the projection formula \cite[Lemma~5.4(iii)]{LM},
specialization amounts to capping the entire specialized
fundamental cycle with this extending class. Since the cycle is
$[C_A]+[C_B]$, the result is the sum of the two component
traces of the restrictions of $dh/h$, with no ambiguity from
their intersection.
On $C_B$ we have $h=1$. On $C_A$ the output satisfies
$f(0)=a_1 B-1=-h$, so the restriction is $df(0)/f(0)$.
The map from the arc component onto $C_A$ in output coordinates is
$(x(z),y(z))\mapsto(zx(z),z^{-1}y(z))$. It fixes $f$, and on normalized
classes its trace in the output stage is multiplication by $W$
by the translation argument of \cite[proof of Lemma~25.4, equation~(235)]{LM}. This proves
\eqref{eq:mixed-exchange}.

The same calculation determines two individual products. Let $b_+$
and $b_-$ represent the logarithmic differential of the leading
coefficient of $f$ at marks $s$ and $-s$. In the above model
$f=(z-s)C(z)/(z+s)$ with $C$ a unit. Indeed $C(s)=J$ and
$C(-s)=-H$, so the determinant of multiplication by $C$ modulo
$z^2-s^2$ is the unit $-JH$. The two leading coefficients of $f$
are $C(s)/(2s)$ and $-2sC(-s)$. Their logarithmic differentials
equal $d\log C(\pm s)$ modulo $ds/s$. Wedging with $ds/s$ kills
the discarded summands. At $s=0$ both $C(\pm s)$ specialize to
$f(0)$. Applying the same projection formula gives $\eta$ on
$C_B$ and its translate on $C_A$. Consequently
\[
                      b_+ V=U b_-=(1+W)\eta .
\]

\subsection{The complement of a quadratic graph}\label{sec:quadratic-graph-complement}
Let $M=\Pj^1\times\Pj^1$, let $D$ be the graph of $[u:v]\mapsto[u^2:v^2]$, and put $X=M\setminus D$. We use $D$ for the pole bound and $S_P=F_P\mathscr L X$. All loop complexes in this example carry the parity grading.

\begin{theorem}[Vanishing for the quadratic graph complement]\label{thm:quadratic-vanishing}
For the polarization $D$, the trace from the arc stage to pole bound two sends $1\in H^0_{\dR}(X)$ to zero. Consequently
\[
                    \LH^{\bar 0}_{\dR}(X)=\LH^{\bar 1}_{\dR}(X)=0.
\]
The parity contact spectral sequence has nonzero differentials on its first two pages and $E_3=0$.
\end{theorem}

\subsubsection*{Geometry and the obstruction to a volume form}

Use homogeneous coordinates $([u:v],[a:b])$ on $M$.  The equation
of $D$ is $av^2-bu^2=0$, so $D$ has bidegree $(2,1)$ and is very
ample.  In particular $X$ is smooth affine, and we take $A=D$ as
polarization.  Projection $p:X\to\Pj^1$ onto the first factor has
the following two trivializations:
\begin{equation}\label{eq:quadratic-graph-charts}
 \begin{gathered}
 X_0=p^{-1}(v\ne0)=\operatorname{Spec}\C[x,w],\qquad
 x=u/v,\quad w=\frac{b}{a-x^2b},\\
 X_\infty=p^{-1}(u\ne0)=\operatorname{Spec}\C[\xi,\zeta],\qquad
 \xi=v/u,\quad \zeta=\frac{a}{b-\xi^2a},\\
 \xi=x^{-1},\qquad \zeta=-x^4w-x^2
       \quad\text{on }X_0\cap X_\infty\cong\Gm\times\A^1.
 \end{gathered}
\end{equation}
Thus $p$ is an affine-line torsor under $\mathcal O_{\Pj^1}(-4)$.
Its analytic fibers are contractible, and hence $p$ is a homotopy
equivalence.  Write $h=p^*c_1(\mathcal O_{\Pj^1}(1))$.  Then
\begin{equation}\label{eq:quadratic-graph-ordinary-ring}
 H^*(X;\C)=\C[h]/(h^2),\qquad |h|=2.
\end{equation}

For a locally nice scheme, its \emph{dimension torsor} is the
\'etale $\Z$-torsor of local integer normalizations of its finite
factors: a smooth comparison of relative dimension $e$ changes
the normalization by $e$.  Two such choices differ by a locally
constant integer.  A nice presentation gives a section of this
torsor.  For the loop ind-scheme these torsors are retained
compatibly under the closed pole inclusions.

\begin{proposition}\label{prop:quadratic-graph-no-volume}
The canonical bundle of $X$ is $p^*\mathcal O_{\Pj^1}(2)$ and
is nontrivial.  Moreover, some pole stage $F_P\mathscr L X$ is
not Zariski-locally nice.  It nevertheless has a finite nice
\'etale atlas.
\end{proposition}
\begin{proof}
Restriction of divisors gives
\[
 \operatorname{Pic}(X)
   =\operatorname{Pic}(M)/\Z[D]
   =\Z^2/\Z(2,1)\cong\Z.
\]
In this quotient the canonical class $(-2,-2)$ equals $(2,0)$,
which is nonzero.  Equivalently, differentiating
\eqref{eq:quadratic-graph-charts} gives
\[
 d\xi\wedge d\zeta=x^2\,dx\wedge dw.
\]
This also identifies the canonical bundle as stated.

For this graph, \cite[Section~6.13.1]{Drinfeld} constructs a map
\[
 \phi:\operatorname{Spec} R\longrightarrow\mathscr L X,
 \qquad R=\{g\in\C[z]:g(0)=g(1)\},
\]
whose pulled-back dimension torsor is not Zariski-locally trivial.
The images of finitely many affine generators of $\mathcal O(X)$
under the corresponding map to $R(\!(t)\!)$ have a common pole bound.
Consequently $\phi$ factors through some $F_P\mathscr L X$.
The dimension torsor of this stage is the restriction of the loop
dimension torsor; see \cite[Section~6.3.8]{Drinfeld}.  A
Zariski-locally nice stage would have a Zariski-locally trivial
dimension torsor, contrary to its pullback by $\phi$.
Finally, the pole stage is affine and locally nice in the
\'etale topology.  Quasi-compactness reduces a nice \'etale atlas
to finitely many charts by \cite[Theorem~3.10 and Remark~3.11]{LM}.
\end{proof}

\subsubsection*{Laurent equations and descent}

A global affine presentation makes the pole schemes explicit.
Put $G=av^2-bu^2$ and, for $0\le i\le2$, set
\[
 A_i=\frac{u^iv^{2-i}a}{G},\qquad
 B_i=\frac{u^iv^{2-i}b}{G}.
\]
The Segre--Veronese embedding of bidegree $(2,1)$ gives
\begin{equation}\label{eq:quadratic-graph-affine-equations}
 X\cong\operatorname{Spec}
 \frac{\C[A_0,A_1,A_2,B_0,B_1,B_2]}
 {\left(A_0-B_2-1,\ I_2
       \begin{pmatrix}A_0&A_1&B_0&B_1\\
                       A_1&A_2&B_1&B_2\end{pmatrix}\right)},
\end{equation}
where $I_2$ denotes all $2\times2$ minors.  Indeed, the minors
are the homogeneous equations of that embedding, and the
hyperplane $A_0-B_2=1$ is the affine chart $G\ne0$.
On $X_0$ the six functions are
\[
 (A_0,A_1,A_2)=(1+x^2w,x+x^3w,x^2+x^4w),\qquad
 (B_0,B_1,B_2)=(w,xw,x^2w).
\]

For a complex algebra $R$, the pole scheme $S_P=F_P\mathscr L X$
is obtained by replacing the six variables in
\eqref{eq:quadratic-graph-affine-equations} by series in
$t^{-P}R[[t]]$ and imposing every Laurent coefficient of the
displayed relations.  Below we retain specified coefficients on compatible finite factors as in Section~\ref{sec:stages}.

On each nice chart of $S_P$, Section~\ref{sec:stages} uses the two-periodized de Rham Borel--Moore complex of a finite factor. On overlaps the smooth relative-dimension shifts are even and disappear in parity. Closed inclusions of stages act by proper trace.
 
The arc stage exhibits an explicit part of this gluing.  Let
$V_0,V_\infty\subset\mathscr L^+X$ be the inverse images of
$X_0,X_\infty$ under evaluation at $t=0$.  They cover
$\mathscr L^+X$, and
\[
 V_0\cong\A^2\times\A^{\Z_{>0}\times\{1,2\}},\quad
 V_\infty\cong\A^2\times\A^{\Z_{>0}\times\{1,2\}},\quad
 V_0\cap V_\infty\cong
       (\Gm\times\A^1)\times\A^{\Z_{>0}\times\{1,2\}}.
\]
Here the finite coordinates are $(x_0,w_0)$, respectively
$(\xi_0,\zeta_0)$, and the gluing is the coefficient expansion of
\eqref{eq:quadratic-graph-charts}; on the overlap $x_0$ is
invertible.  Retaining coefficients through degree $N$ gives
finite factors $\A^{2N+2}$ and
$\Gm\times\A^{2N+1}$.  Their normalized dualizing complexes are
constant sheaves, with parity grading, and their comparisons are
the ordinary restrictions of those constant sheaves.  The
two-open-cover descent triangle therefore identifies $B^{\dR}_0$ with
the two-periodization of
\begin{equation}\label{eq:quadratic-graph-arc-cech}
 \operatorname{fib}\left(
 R\Gamma_{\dR}(\A^2)\oplus R\Gamma_{\dR}(\A^2)
 \xrightarrow{\mathrm{res}_0-\mathrm{res}_\infty}
 R\Gamma_{\dR}(\Gm\times\A^1)\right).
\end{equation}
The difference map on degree-zero cohomology is surjective,
with one-dimensional kernel.  The degree-one cohomology of the
overlap supplies the other class, in degree two of the fiber.
Consequently
\[
 H^*(B^{\dR}_0)=\C[h]/(h^2)
\]
in parity, with $h$ even.  The product is the contact-zero cup
product by \cite[Lemma~11.7, last assertion]{LM}.

\subsubsection*{The logarithmic first-page ring}

Since $D\cong\Pj^1$ and $D^2=4$, its normal circle bundle is
the oriented circle bundle $S\to\Pj^1$ of Euler number $4$.
It is a lens space with complex cohomology
\[
 H^*(S;\C)=\C\cdot1\oplus\C\cdot\zeta_S,
 \qquad |\zeta_S|=3,\qquad \zeta_S^2=0.
\]
For every $m>0$ the contact sector has the homotopy type of $S$
by \cite[Propositions~3.7--3.8]{LM}.

\begin{proposition}\label{prop:quadratic-graph-first-page}
For the polarization $A=D$, the parity-graded logarithmic
first-page algebra is
\begin{equation}\label{eq:quadratic-graph-log-ring}
 E_1
 \cong
 \frac{\C[h,t]\otimes\Lambda(\eta)}{(h^2,ht,h\eta)},
 \qquad |h|=|t|=0,\quad |\eta|=1\pmod2.
\end{equation}
Here $\Lambda(\eta)$ is the exterior algebra on the odd generator
$\eta$. The weights of $h,t,\eta$ are $0,1,1$, respectively, and
the first-page BV operator is $\Delta_1=0$.
The symbols $t^m$ and $t^{m-1}\eta$ represent the classes
$1$ and $\zeta_S$ at contact order $m$.
\end{proposition}
\begin{proof}
The coefficient at weight zero is
\eqref{eq:quadratic-graph-ordinary-ring}.  Positive weights
have the displayed cohomology of $S$.  The common-face product
adds contact orders and takes cup products on $S$ by \cite[Lemma~11.7]{LM}.  The
restriction of $h$ to $S$ vanishes because $H^2(S;\C)=0$.
These statements give all the relations in
\eqref{eq:quadratic-graph-log-ring} and its basis. The source
circle acts trivially on the arc coefficient space. On a positive
contact layer its cohomological operator has degree $-1$ on
$H^*(S;\C)$, which is supported in degrees zero and three;
hence it is zero. The logarithmic source-rotation formula of \cite[Proposition~12.16]{LM}
therefore gives $\Delta_1=0$ also after periodization.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{thm:quadratic-vanishing}}
Write $S_P=F_P\mathscr L X$ and let $[\mathscr L^+X]$ denote the normalized fundamental class of the arc stage. Under the arc-stage de Rham comparison this class is $1\in H^0_{\dR}(X)$. We prove that its proper trace to $S_2$ is zero. We use the parity normalization throughout.

\smallskip\noindent\emph{A proper incidence over $S_1$.}
Let $p:X\to\Pj^1$ be the first projection. Consider pairs $(\gamma,q)\in S_1\times\Pj^1$ for which $p\gamma$ extends across $t=0$ with value $q$. We construct their incidence scheme $Z$. On the affine chart where $q$ is finite, translate the first coordinate by $q$ and the second by $q^2$. Write $z=x-q$, $y=a/b$ and $w=b/(a-x^2b)$ as in \eqref{eq:quadratic-graph-charts}. The functions
\[
  B'_i=z^i w,\qquad A'_i=z^i(y-q^2)w
       =z^i\bigl(1+(2qz+z^2)w\bigr),\qquad 0\leq i\leq2,
\]
are regular on $X\times\A^1_q$: they are linear combinations, with coefficients in $\C[q]$, of the generators in \eqref{eq:quadratic-graph-affine-equations}. These formulas also apply where the affine coordinate $y$ is infinite, by regular extension. Put
\[
  C=1+B'_2,\qquad C_1=A'_1-2q B'_2 .
\]
In the first-coordinate chart $x\ne\infty$ one has $C_1=zC$. The function $C$ vanishes over $x=\infty$: there $y$ is finite and $B'_2=(x-q)^2/(y-x^2)$ has value $-1$. Thus $z=C_1/C$ is a regular coordinate function on $X_C$.

Impose on $S_1\times\A^1_q$ the closed coefficient conditions
\[
                  C\in1+tR[[t]],\qquad C_1\in tR[[t]]
\]
on $R$-valued points. They are finitely many equations since the pole order is bounded. Here $C$ is a unit of $R[[t]]$, so $z=C_1/C\in tR[[t]]$ and $w=B'_0\in t^{-1}R[[t]]$. Conversely, these last two series may be chosen freely: $z^2w\in tR[[t]]$, all six generators have pole order at most one, and the two incidence conditions hold. On the other base chart use $\xi=1/x$, the reciprocal second coordinate, and the fiber coordinate $\zeta$ of \eqref{eq:quadratic-graph-charts}. On the overlap the first-coordinate series is a unit and the two conditions express the same extension of $p\gamma$ to the formal disc. The charts therefore glue to a closed subscheme $Z\subset S_1\times\Pj^1$. Write $\pi:Z\to S_1$ for the projective projection and $e:Z\to\Pj^1$ for the center $q$.

In fact $\pi$ identifies $Z$ with $(S_1)_{\rm red}$.
Given two lifts of an $R$-valued point, work locally on
$\operatorname{Spec}R$ so that each center lies in a standard
affine chart of $\Pj^1$. The corresponding extensions agree on
$\operatorname{Spec} R(\!(t)\!)$, which is schematically dense in
$\operatorname{Spec} R[[t]]$ since multiplication by $t$ is
injective. Separatedness of $\Pj^1$ gives equality of the
extensions, hence of the centers. Thus $\pi$ is a proper
monomorphism and therefore a closed immersion. It is of finite
presentation by the displayed coefficient conditions and the
projective projection. Every field-valued point lifts by
properness of $\Pj^1$. The free series charts show that $Z$ is
reduced, proving the identification. The closed-immersion trace
of Section~\ref{sec:stages} therefore applies to $\pi$ and is
compatible with the subsequent compositions.

\smallskip\noindent\emph{The divisor of arcs.}
In $Z$, the arc stage is the divisor $w_{-1}=0$, where $w_{-1}=[t^{-1}]w$. Indeed, the base series is regular, and on either chart the affine fiber coordinate is the only coordinate allowed a pole. The resulting closed embedding $j:\mathscr L^+X\hookrightarrow Z$ satisfies $\pi j:\mathscr L^+ X\hookrightarrow S_1$. On the chart overlap the transition $\zeta=-x^4w-x^2$ gives $\zeta_{-1}=-q^4 w_{-1}$. Thus the leading fiber coefficient is a regular section of $e^*\mathcal O_{\Pj^1}(-4)$ cutting out $j$. For a point $q_0\in\Pj^1$, let $Y_1(q_0)=e^{-1}(q_0)$. This fiber is the divisor of the pullback of a section of $\mathcal O_{\Pj^1}(1)$ with simple zero at $q_0$.

The divisor Gysin formula applies to both sections. For example, retain base coefficients through order $N+1$ and the fiber coefficients from order $-1$ through order $N$, with $N\geq0$. The transition above and its inverse use only these coefficients: the extra base coefficient accounts for the simple fiber pole. These smooth finite factors over $\Pj^1$ carry the two divisors and the indicated line bundles, and each larger truncation adds affine fibers. In ordinary cohomology of these smooth factors the Gysin images are the respective first Chern classes. After parity normalization this gives the equality of normalized Borel--Moore classes in $Z$
\[
            j_*[\mathscr L^+X]=-4[Y_1(q_0)].
\]
Here and below a divisor class denotes the pushforward of its normalized fundamental class.

\smallskip\noindent\emph{A second free polar coefficient.}
Fix $q_0\in\C^*$ and use the shifted coordinates above with $q=q_0$. Inside $S_2$ the loops with $z\in tR[[t]]$ and $w\in t^{-2}R[[t]]$ form a closed subscheme $Y_2(q_0)$. To prove closedness, impose the finite coefficient equations
\[
 B'_2\in R[[t]],\qquad C_1\in tR[[t]],\qquad A'_2\in tR[[t]] .
\]
They hold for every such pair $(z,w)$. The opens $C(0)\ne0$ and $B'_2(0)\ne0$ cover their common locus since $C(0)=1+B'_2(0)$. On the first open recover $z=C_1/C\in tR[[t]]$. On the second, $A'_1=C_1+2q_0 B'_2$ is a power-series unit because $q_0\ne0$. Here $z=A'_2/A'_1\in tR[[t]]$. Indeed $A'_1$ vanishes over $x=\infty$ and $A'_2=zA'_1$ on the first-coordinate chart. In both cases $w=B'_0$, and the resulting series recover all six generators. Conversely, $z$ and $w$ are free in the specified ranges. This proves the claimed closed presentation.

The map from $Y_1(q_0)$ to $S_2$ factors through $Y_2(q_0)$ as the coordinate hyperplane $[t^{-2}]w=0$. Its normal line is trivial and the Gysin image of its fundamental class is zero: on any common affine truncation this is the divisor of a free affine coordinate. Pushing the displayed divisor relation forward along $Z\xrightarrow{\pi}S_1\hookrightarrow S_2$ now gives
\[
               [\mathscr L^+X]\longmapsto0
                 \quad\text{in } H^*(B^{\dR}_2).
\]
The image of the arc-stage unit is the fusion unit by \cite[Theorem~11.1]{LM} and Theorem~\ref{thm:comparison}. Hence $\LH^*_{\dR}(X)=0$, with zero BV operator.

\smallskip\noindent\emph{The contact differentials.} The class $h$ already dies in $H^*(B^{\dR}_1)$. Indeed, on the arc stage it is represented by the divisor where the base center is $q_0$. This divisor lies in $Y_1(q_0)$ as the hyperplane $w_{-1}=0$. Its fundamental class has zero proper trace to $Y_1(q_0)$, by triviality of the normal line.

The differential $d_r$ lowers contact order by $r$ and reverses parity. By \eqref{eq:quadratic-graph-log-ring}, $d_1(t)=0$. The localization sequence for $S_0\subset S_1$ shows that $d_1(\eta)$ is a nonzero multiple of $h$, since the odd coefficient space at contact one is one-dimensional and $h$ dies at this inclusion. Choose its generator so that $d_1(\eta)=h$. The Leibniz rule and $ht=0$ give
\[
             E_2=\C[t]\otimes\Lambda(\xi),\qquad
             \xi=[t\eta],\qquad \mathrm{wt}(\xi)=2.
\]
The unit survives on $E_2$. Since it maps to zero at $S_2$, the spectral sequence truncated at contact two must kill it by $d_2$. Hence $d_2(\xi)$ is a nonzero scalar. The Leibniz rule gives $E_3=0$ in the full sequence.

\subsubsection*{Symplectic cohomology}

\begin{proposition}\label{prop:quadratic-graph-sh-vanishing}
Equip $X$ with the exact symplectic structure associated to its
affine Stein structure.  Then, with parity grading,
\[
 SH^*(X;\Q)=0.
\]
\end{proposition}
\begin{proof}
\emph{The Stein filling.}
Choose a basis of $H^0(M,\cO(D))$ beginning with the defining
section $\sigma_D$ and use the induced Fubini--Study metric.
In the corresponding affine embedding put $r=\sum_j|f_j|^2$, where
the $f_j$ are the affine coordinates. Then
$-\log\|\sigma_D\|^2=\log(1+r)$. In a local equation $z$ for $D$
this is $-\log|z|^2$ plus a smooth function, so it has no critical
points near $D$. Fix $W=\{r\le R\}$ for $R$ sufficiently large.
The exhaustions
\[
 \phi_\tau=(1-\tau)r+\tau\log(1+r),\qquad 0\le\tau\le1,
\]
have positive Levi forms, since the endpoints induce the Euclidean
and Fubini--Study forms. Moreover,
$\partial_r\phi_\tau=1-\tau+\tau/(1+r)>0$. Thus $\partial W$ is a
regular level throughout the homotopy, and the Liouville forms
on it are positive constant multiples of one another. This gives
a Stein homotopy on $W$. Hence $W\simeq X\simeq\Pj^1$ and its
completion represents the affine Stein deformation class of $X$.

Since $N_{D/M}\cong\cO_{\Pj^1}(4)$, the circle bundle at infinity,
with the boundary orientation of the complement, is the unit circle
bundle of $\cO_{\Pj^1}(-4)$, namely $L(4,1)$. The contact structure
$\xi$ on $\partial W$ is tight by Stein fillability. By
Poincar\'e--Lefschetz duality,
$H^3(W,\partial W;\Z)=H_1(W;\Z)=0$. Hence the generator $h$ of
$H^2(W;\Z)$ restricts to a generator of
$H^2(\partial W;\Z)\cong\Z/4$. The complex line spanned by the
outward normal trivializes the complement of $\xi$ in
$TW|_{\partial W}$, so
\[
 e(\xi)=c_1(TW)|_{\partial W}=-2h|_{\partial W}\ne0.
\]
By \cite[\S5.3, proof of Theorem~5.3]{Avdek} and
\cite[\S2]{PVHMLens}, this contact manifold is obtained by
Legendrian surgery on an unknot in the standard $S^3$ with
$tb=-3$ and rotation number $\pm2$, obtained by two stabilizations
of the same sign. It is supported by an open book with page a
four-holed sphere and monodromy a positive Dehn twist about each
boundary circle. Let $W_0$ be the Stein filling given by attaching
the corresponding Weinstein two-handle to $B^4$.

We show that $W$ and $W_0$ are Stein deformation equivalent.
The spine of this planar open book consists of four circle bundles
over disks, each containing one boundary circle of every page.
The coverings in \cite[Definition~1.4]{LVW} have degree one,
so the base is a disk and branching is impossible. Thus the open
book is uniform and Lefschetz-amenable. By
\cite[Theorem~1.5 and (1.2)--(1.3)]{LVW}, the Stein deformation
classes of its fillings correspond to allowable Lefschetz
fibrations over the disk inducing this open book.

Both fillings have Euler characteristic two. Since the page has
Euler characteristic $-2$, each factorization has four positive
twists. For each of the six pairs of boundary circles, cap the other
two by disks. In the mapping class group of the resulting annulus
relative to its boundary, the prescribed monodromy is the square
of the positive core twist. Each vanishing cycle is homologically
essential by allowability and separates the four circles into sets
of sizes $1+3$ or $2+2$. Its twist contributes one to the annular
exponent precisely when it separates the chosen pair. Summed over
all pairs, each cycle therefore contributes three or four. The
required total is twelve, so all four cycles are boundary-parallel.
Their multiplicities satisfy $m_i+m_j=2$ for all $i\ne j$, giving
$m_i=1$ for every $i$. Hurwitz moves interchange the disjoint
cycles, so there is only one such fibration up to equivalence.

\smallskip\noindent\emph{A loose chart in the product.}
Form the Weinstein product of $W_0$ with the unit cotangent disk
bundle $D^*S^1$, rounding corners. Use the standard Morse
perturbation of the cotangent structure with one critical point of
index zero and one of index one. The sum of the two Weinstein
functions has a single critical point of index three. All other
handles are subcritical. Let $Q,Q'$ be compact regular levels just
below the respective top critical values, with contact forms
$\alpha,\alpha'$ and attaching sets $\Lambda,\Lambda'$. Here
$\Lambda$ is the stabilized unknot and $\Lambda'$ consists of two
points.

We use the flow construction of
\cite[proof of Proposition~3.4]{MurphySiegel}. In the completed factors
the Liouville flows from $Q,Q'$ give coordinates $s,s'$ with
one-forms $e^s\alpha,e^{s'}\alpha'$. On $s+s'=0$ the product
contact form is, up to a positive factor,
$\alpha+e^{-2s}\alpha'$. Simultaneous flow embeds this hypersurface
into a regular level just below the top critical value of the sum.
Indeed, choose that level above the sum of the levels of $Q,Q'$.
Under backward flow each factor descends below its chosen level,
and under forward flow it approaches its top critical point or
escapes. Strict increase and transversality give a unique smooth
crossing time. Each trajectory meets $s+s'=0$ at most once.
The embedding preserves the contact structure since the Liouville
form annihilates its vector field and scales exponentially under
its flow. The stable manifold of the top critical point is the
product of the two stable manifolds. Thus the preimage of the
attaching sphere is $\mathbb R\times\Lambda\times\Lambda'$.

Near one point of $\Lambda'$ use a coordinate $t$ with
$\alpha'=dt$ and $\Lambda'=\{0\}$ in this chart. Putting
$P=e^{-2s}$ gives the contact pair
\[
 \bigl(Q\times(0,\infty)\times(-\epsilon,\epsilon),\
       \ker(\alpha+P\,dt),\ \Lambda\times(0,\infty)\times\{0\}\bigr).
\]
The stabilization gives a contact chart $G$ on a neighborhood of
the closed unit cube in $\mathbb R^3$, with
$G^*\alpha=e^f\alpha_0$, $\alpha_0=dz-y\,dx$, and
$G^{-1}\Lambda$ the standard zigzag arc in the cube. Fix $\rho>1$,
choose $K>\rho\max e^f/\epsilon$ on the cube and $C>K\rho$.
For $u$ in its interior and $|q|,|p|<\rho$, use the Reeb flow
$\varphi$ of $\alpha$ to define
\[
 P=C+Kq,\qquad t=e^{f(u)}p/K,\qquad
 (u,q,p)\longmapsto\bigl(\varphi^{-Pt}G(u),P,t\bigr).
\]
The flow is complete since $Q$ is closed. Recovering $q$ from $P$,
then $u$ by the reverse flow and finally $p$ from $t$ gives a
smooth inverse on the image. The pullback of $\alpha+P\,dt$ is
\[
 e^f\alpha_0-d(Pt)+P\,dt=e^f(\alpha_0-p\,dq).
\]
The preimage of the attaching sphere is the zigzag times $p=0$,
since $t=0$ forces $p=0$ and the flow time then vanishes.
This is a loose chart in the sense of
\cite[Definition~4.3]{Murphy}. Hence the six-dimensional product
is flexible.

\smallskip\noindent\emph{Vanishing.}
We use the parity grading throughout. The trivialization available
when $c_1=0$ supplies an additional integer grading
\cite[Remark~3.1]{MurphySiegel}. Applying
\cite[Theorems~3.2 and~3.3]{MurphySiegel} with zero twisting form
and real coefficients gives
\[
 0=SH^*(W_0\times D^*S^1;\mathbb R)
   \cong SH^*(W_0;\mathbb R)\otimes_{\mathbb R}SH^*(D^*S^1;\mathbb R).
\]
The K\"unneth formula on contractible orbits
\cite[Theorem~A(a)]{Oancea} also suffices here, using the
direct-limit homology convention regraded cohomologically and
reduced modulo two. Both factors are
exact with restricted contact type boundary, and $W_0$ is simply
connected. The contractible summand for $D^*S^1$ is nonzero by
the cotangent loop-space theorem \cite[Corollary~6.1.2]{Abouzaid}, since $S^1$ is
spin and the constant loops are a retract of that loop component.
Thus $SH^*(W_0;\mathbb R)=0$. The oriented Floer complexes and
continuation maps over $\mathbb R$ are obtained by scalar extension
from $\Q$. This extension is exact and faithful and commutes with
the direct limit. Hence $SH^*(W_0;\Q)=0$, and Stein deformation
invariance and passage to the completion give $SH^*(X;\Q)=0$.
\end{proof}

\enlargethispage{2\baselineskip}

\end{document}